\documentclass[12pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{enumitem}
\usepackage[
    colorlinks=true,
    linkcolor=purple,
    citecolor=cyan,
    urlcolor=magenta
]{hyperref}
\usepackage{tikz,tikz-cd}
\usepackage{booktabs}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{maintheorem}{Main Theorem}

\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Ac}{\mathfrak{A}}
\newcommand{\Rc}{\mathscr{R}}
\newcommand{\Mcal}{\mathscr{M}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\D}{\Delta}
\newcommand{\F}{\mathcal F}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Sym}{\operatorname{Sym}}
\numberwithin{equation}{section}

\title[Iterated Aluthge transforms need not converge]{Iterated Aluthge transforms of operators in $\mathrm{II}_1$ factors need not converge}

\author{Soumyashant Nayak}
\address{Statistics and Mathematics Unit, Indian Statistical Institute, 8th Mile, Mysore Road, RVCE Post, Bengaluru, Karnataka 560059, India}
\email{soumyashant@isibang.ac.in}

\author{Renu Shekhawat}
\address{Department of Mathematics, Indian Institute of Science, C. V. Raman Road, Bengaluru, Karnataka 560012, India}
\email{renushekhawa@iisc.ac.in}

\date{}

\begin{document}

\begin{abstract}
For $0<\alpha<1$, the weighted Aluthge transform of a bounded operator $A$ with polar decomposition $A = V|A|$ is given by $\Delta_\alpha(A) := |A|^\alpha V|A|^{1-\alpha}$, and $\Delta_{1/2}$ is the Aluthge transform. Antezana, Pujals and Stojanoff have shown that the iterates $\Delta_\alpha^n(A)$ converge for every matrix $A$. For an operator $T$ in a finite von Neumann algebra with a faithful normal tracial state, Dykema and Schultz conjectured that the Aluthge iterates of $T$ converge in the tracial $L^2$-norm to a normal operator with the same Brown measure as $T$. In this article, we disprove this conjecture. As our main result, we construct an invertible operator $T$ in the hyperfinite $\mathrm{II}_1$ factor whose iterates $\Delta_\alpha^n(T)$ are not Cauchy in the $L^2$-norm. The operator $T$ lies in the $2^\infty$ UHF algebra. Moreover, given a countable set $\Lambda\subseteq(0,1)$, a $T$ can be chosen for all $\alpha\in\Lambda$, so that its iterates $\Delta_\alpha^n(T)$ fail to be Cauchy for every $\alpha\in\Lambda$. As the $2^\infty$ UHF algebra embeds unitally in every $\mathrm{II}_1$ factor in a trace-preserving manner, such operators exist in every $\mathrm{II}_1$ factor. The construction rests on two ideas. Symmetric powers of suitable $2\times2$ matrices yield explicit $d\times d$ matrices whose Aluthge iterates at times of order $\log d$ and $d^2$ stay at an $L^2$-distance bounded away from $0$, showing that the convergence of Aluthge iterates of matrices is not uniform in their size. A Baire category argument, applied to small perturbations built from these matrices, then yields $T$.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

Let $\mathcal H$ be a complex Hilbert space, and let $B(\mathcal H)$ denote the set of bounded operators on $\mathcal H$. For an operator $A\in B(\mathcal H)$, let $\abs{A} := (A^*A)^{1/2}$, and let $A = V\abs{A}$ be its polar decomposition. In the course of his study of $p$-hyponormal operators, Aluthge introduced in \cite{Aluthge90} the operator $\abs{A}^{1/2}V\abs{A}^{1/2}$, now known as the \emph{Aluthge transform} of $A$. It has the same spectrum as $A$ and leaves normal operators unchanged (see \cite{JKP00}). More generally, for $0<\alpha<1$, the \emph{weighted Aluthge transform}, considered by Okubo in \cite{Oku03}, is the map $\Delta_\alpha\colon B(\mathcal H)\to B(\mathcal H)$ given by
\[
    \Delta_\alpha(A) := \abs{A}^\alpha V\abs{A}^{1-\alpha},
\]
so that $\Delta_{1/2}$ is the Aluthge transform. Note that when $A$ is invertible, $\Delta_\alpha(A) = \abs{A}^\alpha A \,\abs{A}^{-\alpha}$ is similar to $A$.

The study of the sequence of iterates, $\{\Delta_{1/2}^n(A)\}_{n \in \N}$, was initiated by Jung, Ko and Pearcy in \cite{JKP00,JKP03}, who asked whether it always converges. For matrices, the answer is yes. After Ando and Yamazaki settled the case of $2\times2$ matrices in \cite{AY03}, Antezana, Pujals and Stojanoff proved in \cite{APS11} that $\Delta_\alpha^n(A)$ converges for every $A \in M_m(\C)$ and every $0 < \alpha < 1$ (see \cite[Theorem 6.1]{APS11} for $\alpha\ne1/2$), and that the limit is a normal matrix with the same eigenvalues as $A$, counted with algebraic multiplicity. In $B(\mathcal H)$ with $\mathcal H$ infinite-dimensional, on the other hand, the answer is no. Ch\=o, Jung and Lee exhibited in \cite{CJL05} a weighted shift whose Aluthge iterates do not converge even in the weak operator topology. Between these two extremes, a natural setting for the question is that of a finite von Neumann algebra, where the Brown measure (see \cite{Brown86}) is the analogue of the distribution of the eigenvalues. For a matrix in $M_m(\C)$, equipped with the normalized trace, the Brown measure is $m^{-1}\sum_{i=1}^m\delta_{\lambda_i}$, where $\lambda_1,\ldots,\lambda_m$ are its eigenvalues counted with algebraic multiplicity. 

Let $\Mcal$ be a finite von Neumann algebra with a faithful normal tracial state $\tr$, and let $\norm{S}_2 := \tr(S^*S)^{1/2}$ denote the corresponding $L^2$-norm. Dykema and Schultz conjectured (see \cite[Conjecture 3.5]{DS09}) that for every $T \in \Mcal$, the Aluthge iterates $\Delta_{1/2}^n(T)$ converge in $L^2$-norm to a normal operator with the same Brown measure as $T$. As the iterates are bounded in operator norm by $\norm{T}$, convergence in $L^2$-norm amounts here to convergence in the strong operator topology of the standard representation of $\Mcal$ on $L^2(\Mcal,\tr)$, the topology of the modified conjecture of Jung, Ko and Pearcy for operators on Hilbert space (see \cite[Conjecture 5.6]{JKP03}). They proved it for the operators $T=U\abs{T}$ in the crossed product $L^\infty(X)\rtimes\mathbb Z$ of $L^\infty(X)$ by an invertible measure-preserving transformation of a probability space $X$, where $U$ is the implementing unitary and $\abs{T}\in L^\infty(X)$ (see \cite[\S5]{DS09}). Our main result shows that the conjecture fails in general. For every $0<\alpha<1$, we construct an invertible operator $T$ in the hyperfinite $\mathrm{II}_1$ factor whose iterates $\Delta_\alpha^n(T)$ are not Cauchy in $L^2$-norm. Moreover, given a countable set $\Lambda\subseteq(0,1)$, the same $T$ can be chosen to work for all $\alpha\in\Lambda$.

Let us recall the model of the hyperfinite $\mathrm{II}_1$ factor that we use. Let $M_{2^s} := M_2(\C)^{\otimes s}$, embedded in $M_{2^{s+1}}$ via the ampliation $B \mapsto B \otimes I_2$, and let $\Ac$ be the norm closure of $\bigcup_s M_{2^s}$, that is, the $2^\infty$ UHF algebra. The normalized traces on the matrix algebras are compatible with these embeddings, and thus define a tracial state $\tr$ on $\Ac$. The weak closure $\Rc$ of $\Ac$ in the GNS representation of $\tr$ is the hyperfinite $\mathrm{II}_1$ factor, and $\tr$ extends to the trace on $\Rc$. Our example operator $T$ is a small perturbation of the positive invertible element,
\[
    D_\infty := \exp\Big(\sum_{j \ge 1} 2^{-j} Z_j\Big) \in \Ac ,
\]
where $Z := \diag(1,-1)$ and $Z_j$ denotes $Z$ placed in the $j^{\mathrm{th}}$ tensor factor. As the $Z_j$ commute, the spectrum of $D_\infty$ is exactly $[e^{-1},e]$ (see \eqref{eq:spec}), whence $e^{-1}I \le D_\infty \le eI$ and $\norm{D_\infty}=\norm{D_\infty^{-1}}=e$. (We explain the choice of $D_\infty$ in \S~\ref{sec:prelim}.) We now state the main result of this article, which is proved in \S~\ref{sec:limit} as Theorem~\ref{thm:main}.

\begin{maintheorem}
Let $0<\alpha<1$. There is a constant $c_\alpha>0$, depending only on $\alpha$, such that for every $\varepsilon>0$, there is an invertible operator $T\in\Ac$ with the following properties:
\begin{enumerate}
    \item[\textup{(i)}] $\norm{T - D_\infty} < \varepsilon$;
    \item[\textup{(ii)}] for every $N \in \N$, there are integers $k > n \ge N$ with
    \[
        \norm{\Delta_\alpha^k(T) - \Delta_\alpha^n(T)}_2 > c_\alpha .
    \]
    In particular, the sequence $\{\Delta_\alpha^n(T)\}_{n \in \N}$ is not Cauchy in the $L^2$-norm.
\end{enumerate}
Moreover, for every countable set $\Lambda \subseteq (0,1)$ and every $\varepsilon>0$, there is a $T$ satisfying \textup{(i)}, and satisfying \textup{(ii)} for every $\alpha \in \Lambda$.
\end{maintheorem}

Every $\mathrm{II}_1$ factor $\Mcal$ contains a unital copy of $\Ac$ on which the trace of $\Mcal$ restricts to $\tr$. To see this, choose a projection $p\in\Mcal$ with $\tr_{\Mcal}(p)=1/2$ and a partial isometry $v\in\Mcal$ with $v^*v=p$ and $vv^*=I-p$. Then $p$ and $v$ generate a unital copy of $M_2(\C)$ in $\Mcal$, whose relative commutant is isomorphic to $p\Mcal p$, and is therefore again a $\mathrm{II}_1$ factor. Repeating this in the successive relative commutants, we obtain mutually commuting unital copies of $M_2(\C)$ in $\Mcal$, which generate a copy of $\Ac$. As each $M_{2^s}$ has a unique tracial state, the trace of $\Mcal$ restricts to $\tr$ on this copy (see \cite{MvN43}). Since every iterate of the invertible element $T$ is invertible, each step of its Aluthge orbit is given by $A\mapsto\abs{A}^\alpha A\,\abs{A}^{-\alpha}$, which involves only the continuous functional calculus. Thus the Aluthge orbit of $T$, together with its $L^2$-distances, is the same whether it is computed in $\Ac$, in $\Rc$ or in $\Mcal$. In particular, the copy of $T$ in $\Mcal$ is an invertible operator within $\varepsilon$ of the copy of $D_\infty$, and it satisfies assertion \textup{(ii)} of the Main Theorem, whence counterexamples to the conjecture of Dykema and Schultz exist in every $\mathrm{II}_1$ factor.

We now sketch our approach. For every $d \ge 1$, let
\[
    D_d:=\diag\big(e^{(d-1-2i)/d}\big)_{0\le i<d}\in M_d(\C).
\]
We construct a matrix $\mathcal P_d=YD_dY^{-1}\in M_d(\C)$, with $Y\in M_d(\C)$ satisfying $\norm{Y},\norm{Y^{-1}}\le e^{1/2}$ (Lemma~\ref{lem:expand}), such that
\[
    \norm{\Delta_\alpha^{d^2}(\mathcal P_d) - \Delta_\alpha^{l_d}(\mathcal P_d)}_2 \longrightarrow b    \qquad (d \to \infty)
\]
for every sequence of times $l_d=o(d^2)$, for example $l_d = \lceil \log d \rceil$ (Proposition~\ref{prop:spin}). Here the $L^2$-norm on $M_d(\C)$ is given by the normalized trace $(1/d)\operatorname{Tr}$, so that $\norm{I}_2=1$, and $b>0$ is a constant depending only on $\alpha$, given explicitly after Proposition~\ref{prop:spin}. Consequently, however large $N$ may be, the Aluthge orbit of $\mathcal P_d$ still moves by more than $b/2$ in $L^2$-norm after time $N$ once $d$ is large enough, although it converges by \cite{APS11}. In other words, the convergence in \cite{APS11} is not uniform in the size of the matrix, even for matrices with eigenvalues in a fixed interval that are diagonalized by similarities of uniformly bounded condition number (see Remark~\ref{rem:modulus}). Indeed, the eigenvalues of $\mathcal P_d$, which are those of $D_d$, lie in $[e^{-1},e]$, and $\norm{Y},\norm{Y^{-1}}\le e^{1/2}$. With this lack of uniformity in mind, we call the Aluthge orbits of the $\mathcal P_d$ \emph{slow}.

By the \emph{tail} of an Aluthge orbit after time $N$, we mean the set of its iterates from time $N$ onwards (see Definition~\ref{def:excursion}). In this language, assertion (ii) of the Main Theorem says that every tail of the Aluthge orbit of $T$ has $L^2$-diameter greater than $c_\alpha$. Here $c_\alpha:=b/2$, although any constant in $(0,b)$ would serve equally well.

It is worth pointing out why the bound on the condition number of $Y$ does not prevent this lack of uniformity. While the bound controls the eigenvectors of $\mathcal P_d$, it says nothing about the gaps between its eigenvalues; as $\mathcal P_d$ has $d$ distinct eigenvalues in $[e^{-1},e]$, the smallest gap is at most $(e-e^{-1})/(d-1)$. Experience with the $2\times2$ case already shows that close eigenvalues slow down the Aluthge iteration. To see this, let $x,y>0$, let $w\in\mathbb R$ be sufficiently small, and put $z:=\frac12\log(x/y)$. Using Lemma~\ref{lem:2x2} (after scaling to determinant $1$), we note that one Aluthge step takes
\[
 \begin{pmatrix}x&w\\0&y\end{pmatrix}
 \quad\text{to}\quad
 Q\begin{pmatrix}x&w'\\0&y\end{pmatrix}Q^*
\]
for some rotation $Q$, where
\[
 w'\approx w\,\frac{\cosh((2\alpha-1)z)}{\cosh z}=w\big(1-2\alpha(1-\alpha)z^2+O(z^4)\big).
\]
The entry $w$ measures how far the matrix is from being normal, and the factor multiplying it is close to $1$ when $x$ and $y$ are close. The $2\times2$ matrix from which we build $\mathcal P_d$ has $x=e^{1/d}$, $y=e^{-1/d}$ and $w=1/d^2$, whence $z=1/d$. Over $k\le d^2$ steps, its off-diagonal entry is thus multiplied by roughly $e^{-2\alpha(1-\alpha)k/d^2}$, and shrinking it by a fixed factor takes about $d^2$ steps. (Larger matrices near a positive diagonal matrix behave in the same way, with one such factor for each pair of eigenvalues; see Lemma~\ref{lem:mult} and Remark~\ref{rem:gaps}.)

In fact, $\mathcal P_d$ is the $(d-1)^{\mathrm{st}}$ symmetric power of this $2\times2$ matrix, with diagonal part $D_d$. As the off-diagonal entry of the $2\times2$ matrix decays so slowly, the rotations in the successive Aluthge steps, each through an angle of order $1/d^2$, add up by time $d^2$ to a total angle which tends to some $\theta_*\in(0,\alpha/2)$ as $d\to\infty$. Let $U_{\theta_*}\in M_d(\C)$ be the $(d-1)^{\mathrm{st}}$ symmetric power of the rotation through $\theta_*$. Passing to symmetric powers, we find that the iterates of $\mathcal P_d$ at times $l_d$ and $d^2$ are close in $L^2$-norm to $D_d$ and $U_{\theta_*}D_dU_{\theta_*}^*$, respectively (see the proof of Proposition~\ref{prop:spin}). By Lemma~\ref{lem:trace}, $\norm{U_{\theta_*}D_dU_{\theta_*}^*-D_d}_2\to b$, and $b>0$ since $\theta_*$ is not a multiple of $\pi$.

The operator $T$ is a norm limit of operators in $\Ac$ built from the matrices $\mathcal P_d$. To place matrices in $\Ac$, we use linear maps $\iota_s\colon M_{2^s}\to\Ac$ which send $D_{2^s}$ to $D_\infty$, commute with the Aluthge transform on invertible matrices, and almost preserve $L^2$-norms (see \S~\ref{sec:prelim}). They are compatible with passing to larger matrix algebras: for $A\in M_{2^s}(\C)$ and $d=2^{s+t}$, the matrix $\hat A:=A\otimes D_{2^t}^{1/2^s}\in M_d(\C)$ satisfies $\iota_{s+t}(\hat A)=\iota_s(A)$ (Lemma~\ref{lem:embed}). We call an operator of the form $SD_\infty S^{-1}$, with $S$ an invertible element of some $M_{2^s}\subseteq\Ac$, a \emph{local conjugate of $D_\infty$}. These are exactly the operators $\iota_s(A)$ with $A$ similar to $D_{2^s}$ (see \S~\ref{sec:prelim}).

The main step is Proposition~\ref{prop:step}. Given $A \in M_{2^s}(\C)$ similar to $D_{2^s}$ and $d=2^{s+t}$ with $t$ large, it provides a matrix $A' \in M_d(\C)$, similar to $D_d$ and within $O(1/d)$ of $\hat A$ in operator norm, whose Aluthge orbit stays $L^2$-close to a unitary conjugate of that of $\mathcal P_d$ for a long time. More precisely, for a unitary $V$ and a time $l$ of order $\log d$, the $j^{\mathrm{th}}$ iterate of $A'$ is within $o(1)$ in $L^2$-norm of $V\Delta_\alpha^j(\mathcal P_d)V^*$ for $l\le j\le d^2$, so the iterates of $A'$ at times $l$ and $d^2$ are, up to $o(1)$, as far apart as those of $\mathcal P_d$. The local conjugate $\iota_{s+t}(A')$ of $D_\infty$ is then close to $\iota_{s+t}(\hat A)=\iota_s(A)$, and the tail of its Aluthge orbit after time $l$ has $L^2$-diameter at least $b-o(1)$.

To find $A'$, we take $A' = X\mathcal P_dX^{-1}$ for a suitable invertible matrix $X$. The iterates of $A'$ and $\mathcal P_d$ are then similar at every time $j$, and a recursion produces invertible matrices $X_j$, with $X_0=X$, such that $\Delta_\alpha^j(A')=X_j\Delta_\alpha^j(\mathcal P_d)X_j^{-1}$ (see \S~\ref{sec:sim}). Our aim is to keep $X_j$ close to a fixed unitary $V$ between times $l$ and $d^2$. Since conjugation by $V$ preserves $L^2$-distances, the iterates of $A'$ at times $l$ and $d^2$ are then roughly as far apart as those of $\mathcal P_d$ (that is, at distance close to $b$), irrespective of the given matrix $A$, and the argument of \S~\ref{sec:limit} needs exactly this independence from $A$. Interestingly, it suffices to make $X_l$ close enough to some unitary at the single time $l$, as this keeps $X_j$ almost constant from then on. Indeed, the quantity $\norm{X_j}_2^2+\norm{X_j^{-1}}_2^2-2$, which measures (in $L^2$-norm) how far $X_j$ is from being unitary, is nonincreasing in $j$, and its decrease at each step dominates $\norm{X_{j+1}-X_j}_2^2$ up to a constant factor (see Proposition~\ref{prop:energy}). The sum of these decreases is at most the value of the quantity at time $l$, itself of the order of the squared $L^2$-distance from $X_l$ to the unitaries, and the triangle and Cauchy--Schwarz inequalities then give
\[
 \norm{X_k-X_l}_2\le\sum_{j=l}^{k-1}\norm{X_{j+1}-X_j}_2\le(k-l)^{1/2}\Big(\sum_{j\ge l}\norm{X_{j+1}-X_j}_2^2\Big)^{1/2},
\]
and $(k-l)^{1/2}\le d$ for $k\le d^2$. In other words, once $X_l$ is within $o(1/d)$ of a unitary $V$ in $L^2$-norm, $X_j$ remains within $o(1)$ of $V$ up to time $d^2$, as required. We cannot settle for $O(1/d)$ at time $l$, as such a bound only yields $\norm{X_{d^2}-X_l}_2=O(1)$, and Remark~\ref{rem:sharp} shows that this cannot be improved.

Let us write $A = SD_{2^s}S^{-1}$. The first choice that comes to mind is $X = S\otimes I$, for which $A'$ is close to $(S\otimes I)D_d(S\otimes I)^{-1} = \hat A$. However, the off-diagonal part of $\mathcal P_d$, of size $O(1/d)$, can then keep $X_l$ at $L^2$-distance of order $1/d$ from the unitaries. Most of the work in \S~\ref{sec:insert} goes into removing this deviation, by means of a correction $\Gamma$ of size $O(1/d)$ and the choice $X = (S\otimes I)(I+\Gamma)$. To explain how $\Gamma$ is found, let $\lambda_i:=e^{(d-1-2i)/d}$ be the $i^{\mathrm{th}}$ diagonal entry of $D_d$, and consider the self-adjoint matrix $X_j^*X_j-I$, which vanishes exactly when $X_j$ is unitary. The unitary part of $X_j$ plays no role here, as $X_{j+1}^*X_{j+1}$ is an explicit function of $X_j^*X_j$ and of the $j^{\mathrm{th}}$ iterate of $\mathcal P_d$ alone (Proposition~\ref{prop:recursion}). Near $X_j^*X_j=I$, and with the iterate of $\mathcal P_d$ replaced by $D_d$, this recursion multiplies, to first order, the $(i,i')$ entry of $X_j^*X_j-I$ by
\[
 \frac{\cosh((2\alpha-1)z)}{\cosh z},\qquad z=\tfrac12\log(\lambda_i/\lambda_{i'}),
\]
which is the same factor as in the $2\times2$ example above (see Lemma~\ref{lem:mult}). This factor is close to $1$ when $\lambda_i$ and $\lambda_{i'}$ are close, and bounded away from $1$ when they are far apart. Consequently, after $l$ steps, the entries joining eigenvalues far apart have become negligible, whereas those joining neighbouring eigenvalues have barely changed; the correction $\Gamma$ is chosen to cancel the latter (see the beginning of \S~\ref{sec:insert}).

Before describing the organization of the article, we point out a few questions that the Main Theorem leaves open. Since the Brown measure is invariant under similarity, every local conjugate of $D_\infty$ has the same Brown measure as $D_\infty$. However, we have no control over the similarities as the local conjugates approach $T$, and the Brown measure does not depend continuously on the operator in the operator norm topology. We therefore do not know whether $T$ is similar to $D_\infty$, or even whether it has the same Brown measure as $D_\infty$. Nor do we know whether the same $T$ works for every $\alpha\in(0,1)$. The restriction to countable sets $\Lambda$ does not come from the Baire category theorem. Indeed, given a compact set $K\subseteq(0,1)$ and $N\in\N$, consider the set of invertible operators $T\in\Rc$ such that, for every $\alpha\in K$, there are integers $k>n\ge N$ with $\norm{\Delta_\alpha^k(T)-\Delta_\alpha^n(T)}_2>c_\alpha$. By the joint continuity of $(\alpha,T)\mapsto\Delta_\alpha^k(T)$, the continuity of $\alpha\mapsto c_\alpha$ and the compactness of $K$, this set is open in operator norm. Since $(0,1)$ is a union of countably many compact sets, countably many such open sets would suffice to treat every $\alpha\in(0,1)$ at once. The restriction comes instead from the density step (Proposition~\ref{prop:indstep}), which treats one value of $\alpha$ at a time, as the normalization of $S$ in Proposition~\ref{prop:old}, the time $l$ and the correction $\Gamma$ in \S~\ref{sec:insert} all depend on $\alpha$. A version of Proposition~\ref{prop:step} that holds simultaneously for all $\alpha$ in a compact set would show that the same $T$ can be chosen for every $\alpha\in(0,1)$.

The article is organized as follows. In \S~\ref{sec:prelim}, we fix the notation, describe the model of the hyperfinite $\mathrm{II}_1$ factor $\Rc$ that we use and the maps $\iota_s$, and define the tails of Aluthge orbits. The matrices $\mathcal P_d$ with slow Aluthge orbits are constructed in \S~\ref{sec:rot}, and the comparison of the Aluthge orbits of two similar matrices is developed in \S~\ref{sec:sim}. These are combined in \S~\ref{sec:insert}, where we perturb a given matrix slightly so that, between times of order $\log d$ and $d^2$, its Aluthge orbit stays $L^2$-close to a fixed unitary conjugate of that of $\mathcal P_d$. At the end of \S~\ref{sec:insert}, we also explain why a tensor product $A'=A\otimes\Omega$ does not serve our purpose, and why restricting the matrices $A$ does not remove the need for the correction $\Gamma$ in our argument. The results of \S~\ref{sec:rot}--\S~\ref{sec:insert} are finite-dimensional and self-contained. Finally, in \S~\ref{sec:limit}, we prove the Main Theorem by the Baire category argument.

We freely use the basic theory of von Neumann algebras, and our general references for it are \cite{KR-I, KR-II}. For the convenience of the reader, Table~\ref{tab:notation} lists the notation used throughout, along with where each item is introduced.

\begin{table}[!htbp]
\small\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lp{0.56\textwidth}l@{}}
\toprule
Symbol & Meaning & Where \\
\midrule
$\D$ & the weighted Aluthge transform $\Delta_\alpha$, for the fixed $\alpha$ & \S~\ref{sec:prelim} \\
$\norm{\cdot}$, $\norm{\cdot}_2$ & the operator norm; the $L^2$-norm of the normalized trace $\tr$ & \S~\ref{sec:prelim} \\
$\otimes$ & the Kronecker product, first factor most significant & \S~\ref{sec:prelim} \\
$M_d$, $\Ac$, $\Rc$ & $M_d(\C)$; the $2^\infty$ UHF algebra; the hyperfinite $\mathrm{II}_1$ factor & \S~\ref{sec:prelim} \\
$M_d^\times$, $M_d^{\mathrm{sa}}$, $M_d^+$ & the invertible, the self-adjoint, and the positive invertible matrices & \S~\ref{sec:prelim} \\
$Z$, $Z_j$ & $\diag(1,-1)$, and its copy in the $j^{\mathrm{th}}$ tensor factor & \S~\ref{sec:prelim} \\
$D_d$ & $\diag(e^{(d-1-2i)/d})_{0\le i<d}$, for every $d\ge1$ & \S~\ref{sec:intro}, \S~\ref{sec:prelim} \\
$D^{(s)}_{\mathrm{tail}}$, $D_\infty$ & the factors of $D_\infty$ after the $s^{\mathrm{th}}$, and the positive element that $T$ approximates & \eqref{eq:model} \\
$\iota_s$ & the injective linear map $B\mapsto B\otimes D^{(s)}_{\mathrm{tail}}$ from $M_{2^s}$ into $\Rc$ & \eqref{eq:stage} \\
local conjugate & $SD_\infty S^{-1}=\iota_s(SD_{2^s}S^{-1})$, with $S\in M_{2^s}$ invertible & \S~\ref{sec:prelim} \\
tail & the iterates of an Aluthge orbit from a given time on & Def.~\ref{def:excursion} \\
$\theta_*$, $b$, $c_\alpha$ & the limiting total angle, the limiting $L^2$-distance between the iterates of $\mathcal P_d$ at times $l_d$ and $d^2$, and $c_\alpha=b/2$ & Lemma~\ref{lem:angles}, Prop.~\ref{prop:spin} \\
$\Sym^{d-1}$ & the $(d-1)^{\mathrm{st}}$ symmetric power & \S~\ref{sec:rot} \\
$g_d$, $\mathcal P_d$ & the $2\times2$ matrix and its symmetric power, the matrix with a slow Aluthge orbit & \S~\ref{sec:rot} \\
$W_d$, $W$ & the first superdiagonal of $\mathcal P_d$, and its block-diagonal part & Lemma~\ref{lem:expand}, Lemma~\ref{lem:short} \\
$Q_\theta$, $U_\theta$ & the rotation through $\theta$, and $\Sym^{d-1}(Q_\theta)$ & \S~\ref{sec:rot} \\
$X_j$, $B_j$ & the implementing similarities of two Aluthge orbits, and $B_j=X_j^*X_j$ & \eqref{eq:similarity} \\
$B\#_\alpha B'$, $\F$ & the weighted geometric mean, and the recursion $B_{j+1}=\F(P_j,B_j)$ & \eqref{eq:rec}, \eqref{eq:Brec} \\
$\mathcal M_D$ & the Schur multiplier $\partial_B\F(D,I)$ & \eqref{eq:mult} \\
$B_j^0$, $\mathbb E_{\mathrm{diag}}$ & the comparison sequence of $A$ with $D_m$, and the projection onto the diagonal matrices & Proposition~\ref{prop:old} \\
$m$, $r$, $d=mr$ & the size of the given matrix $A$; the size of the second tensor factor in $A\otimes D_r^{1/m}$; the size of $A^{(d)}$ & \S~\ref{sec:insert} \\
$D$ & $D_d=D_m\otimes D_r^{1/m}$ (in Lemma~\ref{lem:mult}, any positive diagonal matrix) & \S~\ref{sec:insert} \\
$\mathbb E$ & the projection onto the $m$ diagonal blocks of size $r$ (the eigenvalue clusters) & \S~\ref{sec:insert} \\
degree & the grading of $M_d$ by the difference $v-u$ of the indices within blocks & \S~\ref{sec:insert} \\
$\bar B_j$, $L_j$, $K_j$ & the comparison sequence of $A\otimes D_r^{1/m}$ with $D$, and the derivatives of $\F$ along it & Lemmas~\ref{lem:tensorrec},~\ref{lem:linmaps} \\
$Y_j$, $\Gamma$, $J_j$ & the first-order response to $W$, the correction, and the first-order response to $\Gamma$ & Lemmas~\ref{lem:response},~\ref{lem:propagate} \\
$A^{(d)}$ & the perturbation of $A\otimes D_r^{1/m}$ built from $\mathcal P_d$ & Lemma~\ref{lem:accuracy} \\
\bottomrule
\end{tabular}
\caption{Notation.}
\label{tab:notation}
\end{table}

\section{Notation and preliminaries}\label{sec:prelim}

In this section, we document notation, describe our model of the hyperfinite $\mathrm{II}_1$ factor and the maps $\iota_s$ that place matrices in it, and make precise the kind of nonconvergence that we establish.

Throughout this article, $0 < \alpha < 1$ is fixed (except in \S~\ref{sec:limit}, where several values of $\alpha$ are considered simultaneously), and constants may depend on $\alpha$. We write $\D$ for $\Delta_\alpha$, take $\N=\{0,1,2,\ldots\}$, and denote the operator norm by $\norm{\cdot}$. Since the polar decomposition of an element of a von Neumann algebra $\Mcal$ lies in $\Mcal$, the map $\D$ restricts to a map $\D\colon\Mcal\to\Mcal$, and we use it mainly for $\Mcal=M_d(\C)$ and $\Mcal=\Rc$. The sequence, $\{\D^n(A)\}_{n \ge 0}$, is called the \emph{Aluthge orbit} of $A$, and $\D^n(A)$ is called its $n^{\mathrm{th}}$ \emph{iterate}. For an invertible operator $A$ with polar decomposition $A = V\abs{A}$, the factor $V$ is unitary, and
\[
    \D(A) = \abs{A}^\alpha V \abs{A}^{1-\alpha} = \abs{A}^\alpha A \abs{A}^{-\alpha};
\]
in particular, $\D(A)$ is again invertible and similar to $A$. Thus $\D$ maps the set $\Mcal^\times$ of invertible elements of $\Mcal$ into itself, and it is continuous there in operator norm, as $A\mapsto\abs{A}^{\pm\alpha}$ is.

For $d \ge 1$, we denote $M_d(\C)$ simply by $M_d$, and equip it with the normalized trace $\tr\colon M_d\to\C$, $\tr(Y) := (1/d)\sum_i Y_{ii}$, so that $\tr(I)=1$. We write $M_d^\times$ for the set of invertible matrices in $M_d$, $M_d^{\mathrm{sa}}$ for the real vector space of self-adjoint matrices, and $M_d^+$ for the set of positive invertible matrices, an open subset of $M_d^{\mathrm{sa}}$. Both for matrices and for operators in $\Rc$, we denote the $L^2$-norm and the corresponding inner product by
\[
    \norm{Y}_2 := \tr(Y^*Y)^{1/2},
    \qquad
    \ip{Y}{Y'}_2 := \tr(Y'^*Y)
\]
and we note that $\norm{Y}_2 \le \norm{Y}$. Unless stated otherwise, the symbols $O(\cdot)$ and $o(\cdot)$ refer to the limit $d \to \infty$, with implied constants that may depend on $\alpha$ and on any data declared to be fixed, but never on $d$.

The two norms serve different purposes. The operator norm controls invertibility and products, and we use it to say how close two operators are and to bound the nonlinear remainders in \S~\ref{sec:sim} and \S~\ref{sec:insert}. The diameters of the tails of Aluthge orbits are measured in the $L^2$-norm, and so is the failure of a similarity to be unitary in Proposition~\ref{prop:energy}. On $M_d$, the $L^2$-norm is much smaller than the operator norm for matrices of small rank, as a matrix of rank $k$ and operator norm $\delta$ has $L^2$-norm at most $\delta(k/d)^{1/2}$. We use this in Lemma~\ref{lem:short}, where $m-1$ entries of size $O(1/d)$ are discarded at a cost of $O(d^{-3/2})$ in $L^2$-norm. In the other direction, one only has $\norm{Y}\le d^{1/2}\norm{Y}_2$ for $Y\in M_d$, and we pass from the $L^2$-norm to the operator norm only in a fixed dimension (in Proposition~\ref{prop:old}). The two norms interact through the inequality $\norm{Y_1HY_2}_2\le\norm{Y_1}\norm{H}_2\norm{Y_2}$.

For matrices $B \in M_p$ and $B' \in M_q$, their Kronecker product $B \otimes B' \in M_{pq}$ is the block matrix whose $(i,i')$ block is $B_{ii'}B'$. This identifies $M_p \otimes M_q$ with $M_{pq}$, and the row with index $u$ in the $i^{\mathrm{th}}$ block row of $B\otimes B'$ has index $qi+u$. The rows and columns of $M_{2^s}$ are indexed by $0, \ldots, 2^s - 1$, written in binary with $s$ digits. Under the identification of $M_{2^s} \otimes M_{2^t}$ with $M_{2^{s+t}}$, the first factor carries the $s$ most significant (leftmost) digits, and the second factor the $t$ least significant digits. Writing $(i,u)$ for the index $2^ti+u$, with $0\le i<2^s$ and $0\le u<2^t$, the entry of $B\otimes I_{2^t}$ in positions $(i,u),(i',v)$ is thus $B_{ii'}\delta_{uv}$. If $D' \in M_{2^s}$ and $D'' \in M_{2^t}$ are diagonal, then so is $D' \otimes D''$, with the entry $D'_{ii}D''_{uu}$ in position $2^t i + u$.

Let $\Ac$ and $\Rc$ be as in the introduction, and recall that $\Rc$ is the hyperfinite $\mathrm{II}_1$ factor (see \cite[\S~12.2]{KR-II}). For each $s$, the tensor factors after the $s^{\mathrm{th}}$ generate a copy $\Ac^{(s)}$ of $\Ac$ commuting with $M_{2^s}$, and $\Ac$ is the tensor product of $M_{2^s}$ and $\Ac^{(s)}$. For $B\in M_{2^s}$ and $H\in\Ac^{(s)}$, we write $B\otimes H$ for the product of $B$ and $H$ in $\Ac$. When $H$ lies in the matrix algebra of the factors $s+1,\ldots,s+t$, this is just the Kronecker product of $B$ and $H$. Note that the trace is multiplicative on such products, that is, $\tr(B\otimes H)=\tr(B)\tr(H)$. With $Z=\diag(1,-1)$ and $Z_j$ as in the introduction, for $s \ge 0$ we set
\begin{equation}\label{eq:model}
    D_{2^s} := \exp\Big(\sum_{j=1}^{s} 2^{-j} Z_j\Big) \in M_{2^s},
    \qquad
    D^{(s)}_{\mathrm{tail}} := \exp\Big(\sum_{j > s} 2^{-j} Z_j\Big) \in \Ac^{(s)},
    \qquad
    D_\infty := D^{(0)}_{\mathrm{tail}} .
\end{equation}
As the $Z_j$ commute, the exponential of their weighted sum is the product of the individual exponentials, whence
\begin{equation}\label{eq:split}
    D_\infty = D_{2^s}\otimes D^{(s)}_{\mathrm{tail}} \qquad\text{for every } s\ge0 .
\end{equation}
In our indexing of $M_{2^s}$, we have $D_{2^s} = \diag(e^{(2^s-1-2i)/2^s})_{0 \le i < 2^s}$. Indeed, if $i=\sum_{j\le s}\xi_j2^{s-j}$ with binary digits $\xi_j\in\{0,1\}$, then the exponent $\sum_{j \le s} 2^{-j}(1-2\xi_j)$ equals $(2^s - 1 - 2i)/2^s$. This is consistent with the matrices $D_d:=\diag(e^{(d-1-2i)/d})_{0\le i<d}$ of the introduction, which we use for every $d\ge1$. The exponent of $D^{(s)}_{\mathrm{tail}}$ is self-adjoint with norm at most $\sum_{j>s}2^{-j}=2^{-s}$, so $D^{(s)}_{\mathrm{tail}}$ is positive and $\norm{D^{(s)}_{\mathrm{tail}} - I} \le e^{2^{-s}} - 1$.

For $D_\infty$ itself, we can say more. As the $Z_j$ commute and each has spectrum $\{1,-1\}$, they generate a commutative C$^*$-subalgebra of $\Ac$ isomorphic to the algebra of continuous functions on the space of sequences $x=(x_j)_{j\ge1}$ with $x_j\in\{1,-1\}$, in which $Z_j$ corresponds to the coordinate function $x\mapsto x_j$. The exponent of $D_\infty$ then corresponds to the function $x\mapsto\sum_{j\ge1}2^{-j}x_j$, whose range is $[-1,1]$, as every $y\in[-1,1]$ equals $\sum_{j\ge1}2^{-j}(2\xi_j-1)$, where the $\xi_j\in\{0,1\}$ are the binary digits of $(y+1)/2$. Hence
\begin{equation}\label{eq:spec}
    \sigma(D_\infty)=[e^{-1},e],\qquad \norm{D_\infty}=\norm{D_\infty^{-1}}=e .
\end{equation}

The exponential form of $D_\infty$ makes two of its features apparent. By \eqref{eq:split}, $D_\infty$ is an infinite tensor product of the positive $2\times2$ matrices $e^{2^{-j}Z}$, with the first $s$ factors forming $D_{2^s}$. Moreover, the logarithms of the eigenvalues of $D_{2^s}$ are equally spaced. Up to a change of orthonormal basis, a positive matrix with this property is a symmetric power of a positive $2 \times 2$ matrix, and we build the slow Aluthge orbits of \S~\ref{sec:rot} inside such symmetric powers. Weights $\lambda2^{-j}$ with $\lambda>0$ in place of $2^{-j}$ have the same property, and, with the obvious changes, the construction goes through for them, with $[e^{-\lambda},e^{\lambda}]$ in place of $[e^{-1},e]$ and with different constants.

Matrices in $M_{2^s}$ are placed in $\Rc$ by means of the injective linear maps
\begin{equation}\label{eq:stage}
    \iota_s\colon M_{2^s}\to\Ac\subseteq\Rc,\qquad \iota_s(B) := B \otimes D^{(s)}_{\mathrm{tail}} .
\end{equation}
In other words, $\iota_s$ is the ampliation $B\mapsto B\otimes I$ of $M_{2^s}$ into $\Ac$, twisted by the positive element $D^{(s)}_{\mathrm{tail}}$ commuting with $M_{2^s}$. The twist makes $\iota_s$ fail to be multiplicative (it is still linear), but it gives $\iota_s(D_{2^s}) = D_\infty$, whereas the ampliation only gives $D_{2^s}\otimes I\approx D_\infty$. In the next lemma, we record the properties of these maps that we need.

\begin{lemma}\label{lem:embed}
Let $m=2^s$ and $r=2^t$, let $B\in M_m$, and let $\iota_s$ be the map \eqref{eq:stage}, with $D^{(s)}_{\mathrm{tail}}$ and $D_\infty$ as in \eqref{eq:model}. Then we have the following:
\begin{enumerate}
\item[\textup{(a)}] $\iota_s(D_m)=D_\infty$, and $\iota_s(B)=\iota_{s+t}(B\otimes D_r^{1/m})$.
\item[\textup{(b)}] $\D^n(\iota_s(B))=\iota_s(\D^n(B))$ for invertible $B$ and all $n$.
\item[\textup{(c)}] $\|\iota_s(B)\|_2=\|D^{(s)}_{\mathrm{tail}}\|_2\,\|B\|_2$ and
$\|\iota_s(B)\|\le e^{2^{-s}}\|B\|$, where $\|D^{(s)}_{\mathrm{tail}}\|_2\to1$ as $s\to\infty$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The first assertion is a restatement of \eqref{eq:split}. For the second, we split off the tensor factors $s+1,\ldots,s+t$ of $D^{(s)}_{\mathrm{tail}}$, that is,
\[
    D^{(s)}_{\mathrm{tail}}=\exp\Big(\sum_{j=s+1}^{s+t}2^{-j}Z_j\Big)\,D^{(s+t)}_{\mathrm{tail}},
\]
and observe that the first factor is $D_r^{1/m}$, placed in these tensor positions, as $2^{-j}=m^{-1}2^{-(j-s)}$. Consequently,
\[
    \iota_s(B)=B\otimes D^{(s)}_{\mathrm{tail}}=(B\otimes D_r^{1/m})\otimes D^{(s+t)}_{\mathrm{tail}}=\iota_{s+t}(B\otimes D_r^{1/m}).
\]

(b) Let $H=D^{(s)}_{\mathrm{tail}}$. As $H$ is positive and commutes with $M_m$, we have $|B\otimes H|=|B|\otimes H$ and
$|B\otimes H|^{\pm\alpha}=|B|^{\pm\alpha}\otimes H^{\pm\alpha}$, so
$\D(B\otimes H)=\D(B)\otimes H$, and (b) follows by induction.

(c) Using the multiplicativity of the trace, we get $\|B\otimes H\|_2^2=\tr(B^*B)\tr(H^2)$. Since $\|H-I\|\le e^{2^{-s}}-1$, it follows that $\|H\|_2\to1$ and $\|H\|\le e^{2^{-s}}$.
\end{proof}

Assertions (a) and (b) amount to saying that the diagrams
\[
\begin{tikzcd}[column sep=large]
M_{m} \arrow[rr,"B\,\mapsto\, B\otimes D_r^{1/m}"] \arrow[dr,"\iota_s"'] && M_{mr} \arrow[dl,"\iota_{s+t}"] \\
& \Rc &
\end{tikzcd}
\qquad
\begin{tikzcd}[column sep=large]
M_m^{\times} \arrow[r,"\D"] \arrow[d,"\iota_s"'] & M_m^{\times} \arrow[d,"\iota_s"] \\
\Rc \arrow[r,"\D"] & \Rc
\end{tikzcd}
\]
commute. By the first diagram, a perturbation of $B\otimes D_r^{1/m}$ in $M_{mr}$ is a perturbation of the operator $\iota_s(B)$ in $\Rc$. By the second, $\iota_s$ carries Aluthge orbits of invertible matrices to Aluthge orbits in $\Rc$.

For $s\ge0$ and an invertible $S\in M_{2^s}$, regarded as an element of $\Ac$, we call $SD_\infty S^{-1}$ a \emph{local conjugate of $D_\infty$}. By \eqref{eq:split},
\[
    SD_\infty S^{-1}=(SD_{2^s}S^{-1})\otimes D^{(s)}_{\mathrm{tail}}=\iota_s(SD_{2^s}S^{-1}),
\]
so the local conjugates of $D_\infty$ are exactly the operators $\iota_s(A)$ with $s\ge0$ and $A\in M_{2^s}$ similar to $D_{2^s}$. By Lemma~\ref{lem:embed}(b), the Aluthge orbit of such an operator is the image under $\iota_s$ of the Aluthge orbit of $A$, and thus converges in operator norm by \cite{APS11}. The operator $T$ of the Main Theorem is obtained in \S~\ref{sec:limit} as a norm limit of local conjugates of $D_\infty$.

We now define the tails of Aluthge orbits.

\begin{definition}\label{def:excursion}
Let $T$ be an invertible operator in $\Rc$, and let $N \in \N$. The \emph{tail} of the Aluthge orbit of $T$ after time $N$ is the set $\{\D^n(T)\}_{n\ge N}$, and its \emph{$L^2$-diameter} is $\sup_{k>n\ge N}\norm{\D^k(T)-\D^n(T)}_2$.
\end{definition}

The Aluthge orbit of $T$ is Cauchy in $L^2$-norm if and only if the $L^2$-diameters of its tails tend to $0$ as $N\to\infty$. For $c>0$, the tail after time $N$ has $L^2$-diameter greater than $c$ if and only if $\norm{\D^k(T)-\D^n(T)}_2>c$ for some integers $k>n\ge N$. This is an open condition in operator norm on the set of invertible operators, as each $\D^k$ is continuous in operator norm there and $\norm{\cdot}_2 \le \norm{\cdot}$.

\section{Matrices with slow Aluthge orbits}\label{sec:rot}

In this section, we construct $d \times d$ matrices such that, for every sequence $l_d=o(d^2)$, the $L^2$-distance between their iterates at times $l_d$ and $d^2$ is bounded away from $0$ as $d\to\infty$. Their Aluthge orbits are the slow ones mentioned in the introduction. We index the rows and columns of $M_d$ by $0,\ldots,d-1$, recall that $D_d=\diag(e^{(d-1-2i)/d})_{0\le i<d}$, and set
\begin{equation}\label{eq:Pd}
 g_d:=\begin{pmatrix}e^{1/d}&1/d^2\\0&e^{-1/d}\end{pmatrix},
 \qquad \mathcal{P}_d:=\Sym^{d-1}(g_d).
\end{equation}

Here $\Sym^{d-1}(\C^2)$ is the subspace of $(\C^2)^{\otimes(d-1)}$ consisting of the tensors fixed by all permutations of the tensor factors, with the inherited inner product, and for a $2\times2$ matrix $B$, $\Sym^{d-1}(B)$ is the restriction of $B^{\otimes(d-1)}$ to this subspace. If $e_1,e_2$ denote the standard basis of $\C^2$, the normalized symmetrizations of the tensors with $i$ copies of $e_2$ and $d-1-i$ copies of $e_1$ ($0\le i<d$) form an orthonormal basis of $\Sym^{d-1}(\C^2)$, which we call the \emph{weight basis}. We use it to identify $\Sym^{d-1}(\C^2)$ with $\C^d$, and so regard $\Sym^{d-1}$ as a map $\Sym^{d-1}\colon M_2(\C)\to M_d$. Clearly $\Sym^{d-1}(\diag(e^{1/d},e^{-1/d}))$ multiplies the $i^{\mathrm{th}}$ basis vector by $e^{(d-1-i)/d}e^{-i/d}$, so it equals $D_d$. Note that the map $\Sym^{d-1}$ is multiplicative and $*$-preserving, though not linear (its entries are homogeneous polynomials of degree $d-1$ in the entries of $B$). Consequently, it preserves positivity and commutes with real powers of positive invertible matrices (to see this, diagonalize, apply the map, and take the power). In particular, $\abs{\Sym^{d-1}(B)}=\Sym^{d-1}(\abs{B})$, and so $\Sym^{d-1}$ commutes with $\D$ on invertible matrices.

We chose the scales in $g_d$ with the heuristic of the introduction in mind. As the diagonal entries $e^{\pm1/d}$ of $g_d$ differ by $2\sinh(1/d)\approx2/d$, its off-diagonal entry, of size $1/d^2$, decays only over about $d^2$ Aluthge steps, during which the rotation angles accumulate to a total bounded below by a positive constant independent of $d$. In $M_2(\C)$ itself, this rotation is barely visible, as $g_d$ is $O(1/d)$-close to the identity, and so conjugating it by a rotation through a fixed angle moves it by only $O(1/d)$. Passing to symmetric powers changes this. As $\Sym^{d-1}$ is multiplicative, it turns conjugation by a rotation into conjugation by the symmetric power of that rotation, and it also spreads the eigenvalues out: the eigenvalues $e^{(d-1-2i)/d}$ of $D_d$ lie in $[e^{-1},e]$ and become dense in it as $d\to\infty$. Consequently, conjugating $D_d$ by the symmetric power of a rotation through a fixed angle changes it, in $L^2$-norm, by an amount bounded below by a positive constant independent of $d$ (Lemma~\ref{lem:trace}). The size $1/d^2$ of the off-diagonal entry also makes the first-order term $W_d$ of Lemma~\ref{lem:expand} of operator norm $O(1/d)$, as required by the linearization in \S~\ref{sec:insert}. The construction goes through with $\lambda'/d^2$ in place of $1/d^2$, for any $\lambda'>0$ such that $\lambda'\theta_*$ is not a multiple of $\pi$, with $\lambda'\theta_*$ in place of $\theta_*$ and $e^{\lambda'/2}$ in place of $e^{1/2}$ in Lemma~\ref{lem:expand}; if $\lambda'\theta_*$ is a multiple of $\pi$, the limit $b$ in Proposition~\ref{prop:spin} vanishes.

The main result of this section is Proposition~\ref{prop:spin}. Its proof combines an exact formula for the Aluthge transform of an upper triangular $2\times2$ matrix (Lemma~\ref{lem:2x2}), the effect of conjugating $D_d$ by the symmetric power of a rotation (Lemma~\ref{lem:trace}) and an expansion of the symmetric powers of upper triangular $2\times2$ matrices (Lemma~\ref{lem:expand}), while Lemma~\ref{lem:angles} follows the rotation angles along the Aluthge orbit of $g_d$. Later, in \S~\ref{sec:insert}, conjugates of $\mathcal P_d$ with $d=mr$ serve as perturbations of $A\otimes D_r^{1/m}$ for a given matrix $A\in M_m$.

\begin{lemma}\label{lem:2x2}
Let $a>0$ and $w\in\mathbb R$ with $(a,w)\ne(1,0)$, and define $G(w)\in M_2(\mathbb R)$ and $\tau>0$ by
\[
 G(w):=\begin{pmatrix}a&w\\0&a^{-1}\end{pmatrix},\qquad \cosh(2\tau)=\frac{a^2+a^{-2}+w^2}{2}.
\]
Then $\D(G(w))=Q_{\beta}\,G(w')\,Q_{\beta}^*$, where $Q_\beta$ is the rotation of $\mathbb R^2$ through an angle $\beta$ with $\abs{\beta}<\pi/2$, viewed as a unitary $2\times2$ matrix, and
\[
 w'=w\,\frac{\cosh((2\alpha-1)\tau)}{\cosh \tau},\qquad
 \tan\beta=\frac{aw\sinh(\alpha \tau)}
 {a^2\sinh(\alpha \tau)+\sinh((2-\alpha)\tau)} .
\]
\end{lemma}
\begin{proof}
Throughout the proof, $\operatorname{Tr}$ denotes the usual (unnormalized) trace of a $2\times2$ matrix. Our strategy is to write $\abs{G(w)}^\alpha$ as a rotation times an upper triangular matrix. Conjugation by the triangular factor keeps $G(w)$ upper triangular with the same diagonal, and the rotation turns out to be $Q_\beta$.

Let $H:=|G(w)|$. As $\det H=1$, the eigenvalues of $H$ are $e^{\pm \tau}$ for some $\tau \ge 0$, and the identity $\operatorname{Tr}(H^2)=\operatorname{Tr}(G(w)^*G(w))=a^2+w^2+a^{-2}$ gives the stated equation for $\tau$. Since $(a,w)\ne(1,0)$, $H$ is not the identity, whence $\tau>0$. Now consider the real QR factorization $H^\alpha=VR$, with $V$ orthogonal and $R$ upper triangular with positive diagonal. Both $\det H^\alpha=1$ and $\det R$ are positive, so $\det V=1$, and then $\det R=1$ as well. Thus $V$ is a rotation, say $V=Q_\beta$, and $R=\left(\begin{smallmatrix}\rho&\sigma\\0&\rho^{-1}\end{smallmatrix}\right)$ for some $\rho>0$. A direct computation shows that
\[
 RG(w)R^{-1}=\begin{pmatrix}a&\rho^2w+\rho\sigma(a^{-1}-a)\\0&a^{-1}\end{pmatrix},
\]
and hence
\[
 \D(G(w))=H^\alpha G(w)H^{-\alpha}=V\,RG(w)R^{-1}\,V^*=Q_{\beta}G(w')Q_{\beta}^*,\qquad w'=\rho^2w+\rho\sigma(a^{-1}-a).
\]
Since $R^*R=H^{2\alpha}$, we can read off $\rho^2=(H^{2\alpha})_{11}$ and $\rho\sigma=(H^{2\alpha})_{12}$, that is, $w'=w(H^{2\alpha})_{11}+(a^{-1}-a)(H^{2\alpha})_{12}$.

For the powers of $H$, note that any function of the $2\times2$ matrix $H^2$ agrees with the linear polynomial in $H^2$ that interpolates it at the eigenvalues $e^{\pm2\tau}$ of $H^2$. Thus, for $q\in\mathbb R$,
\[
 H^q=\frac{\sinh(q\tau)}{\sinh(2\tau)}H^2+
       \frac{\sinh((2-q)\tau)}{\sinh(2\tau)}I ,
 \qquad
 H^2=G(w)^*G(w)=\begin{pmatrix}a^2&aw\\aw&w^2+a^{-2}\end{pmatrix}.
\]
Taking $q=2\alpha$ in the expression for $w'$ and using $a^2+(a^{-1}-a)a=1$, we arrive at
\[
 w'=w\,\frac{\sinh(2\alpha \tau)+\sinh((2-2\alpha)\tau)}{\sinh(2\tau)},
\]
and the identities $\sinh x+\sinh y=2\sinh\frac{x+y}{2}\cosh\frac{x-y}{2}$ and $\sinh(2\tau)=2\sinh \tau\cosh \tau$ turn this into the stated formula for $w'$. As for $\beta$, the first column of $H^\alpha=VR$ is $\rho$ times the first column $(\cos\beta,\sin\beta)$ of $V$, since $R$ is upper triangular. Hence $\tan\beta$ is the ratio of the two entries in the first column of $H^\alpha$, and the interpolation formula with $q=\alpha$ yields the stated value. Finally, the first of these entries, a diagonal entry of the positive matrix $H^\alpha$, is positive, whence $\cos\beta>0$, that is, $\abs{\beta}<\pi/2$.
\end{proof}

Our second computation concerns the conjugation of $D_d$ by symmetric powers of rotations.

\begin{lemma}\label{lem:trace}
Let $\phi\in\mathbb R$, let $Q_\phi$ be the rotation through $\phi$, as in Lemma~\ref{lem:2x2}, and let $U_\phi:=\Sym^{d-1}(Q_\phi)$, which is a unitary on $\Sym^{d-1}(\C^2)=\C^d$. Let $\chi\ge0$ be defined by $\sinh(\chi/2)=\sinh(1/d)\abs{\cos\phi}$. Then
\[
 \|U_\phi D_dU_\phi^*-D_d\|_2^2
 =\frac{2\sinh2}{d\sinh(2/d)}-\frac{2\sinh(d\chi)}{d\sinh\chi},
\]
with the convention $\sinh(d\chi)/(d\sinh\chi)=1$ for $\chi=0$. As $d\to\infty$,
\[
 \|U_\phi D_dU_\phi^*-D_d\|_2^2
 \longrightarrow \sinh2-\frac{\sinh(2\cos\phi)}{\cos\phi}
\]
uniformly in $\phi$, where the quotient is interpreted as $2$ when $\cos\phi=0$. The limit is positive unless $\phi\in\pi\mathbb Z$.
\end{lemma}
\begin{proof}
We reduce the computation to the trace of a symmetric power of a $2\times2$ matrix, which only depends on the eigenvalues of that matrix. Recall that $\|VDV^*-D\|_2^2=2\|D\|_2^2-2\tr(D\,VDV^*)$ for unitary $V$ and self-adjoint $D$. We use this for $D=D_d=\Sym^{d-1}(e^{Z/d})$, where $Z=\diag(1,-1)$, and observe that $U_\phi D_d U_\phi^* = \Sym^{d-1}(Q_\phi e^{Z/d} Q_\phi^*)$. As $\Sym^{d-1}$ is multiplicative, $\tr(D\,U_\phi DU_\phi^*)=\tr\Sym^{d-1}(h_\phi)$, where $\tr$ is the normalized trace on $M_d$ and
\[
 h_\phi:=e^{Z/d}\,Q_\phi e^{Z/d}Q_\phi^*,\qquad
 \det h_\phi=1,\qquad
 \operatorname{Tr} h_\phi=2+4\sinh^2(1/d)\cos^2\phi .
\]
To verify the formula for the trace, write $e^{Z/d}=\cosh(1/d)I+\sinh(1/d)Z$ and use
\[
 Q_\phi ZQ_\phi^*=\cos(2\phi)Z+\sin(2\phi)\begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
which yields $\operatorname{Tr} h_\phi=2\cosh^2(1/d)+2\sinh^2(1/d)\cos(2\phi)$. Now, if a $2\times2$ matrix $h$ has eigenvalues $\mu_1\ne\mu_2$, then the eigenvalues of $\Sym^{d-1}(h)$ are $\mu_1^{d-1-i}\mu_2^{i}$, $0\le i<d$, and its normalized trace is $(\mu_1^d-\mu_2^d)/(d(\mu_1-\mu_2))$. The eigenvalues of $h_\phi$ are $e^{\pm\chi}$, where $2\cosh\chi=\operatorname{Tr} h_\phi$, that is, $\sinh(\chi/2)=\sinh(1/d)\abs{\cos\phi}$. Hence $\tr\Sym^{d-1}(h_\phi)=\sinh(d\chi)/(d\sinh\chi)$, and taking $\phi=0$, we get $\|D_d\|_2^2=\sinh2/(d\sinh(2/d))$. This proves the stated identity.

For the limit, let $\psi\colon\mathbb R\to\mathbb R$ be given by $\psi(x):=\sinh(2x)/(2x)$ for $x\ne0$ and $\psi(0):=1$. As $d\to\infty$, both $d\chi$ and $d\sinh\chi$ tend to $2\abs{\cos\phi}$ uniformly in $\phi$. Hence $\sinh(d\chi)/(d\sinh\chi)\to\psi(\cos\phi)$, and likewise, $\sinh2/(d\sinh(2/d))\to\sinh2/2$. The left-hand side of the identity therefore tends to $2\psi(1)-2\psi(\cos\phi)$, which is the stated limit. As $\psi$ is even, continuous and strictly increasing on $[0,1]$, this limit is nonnegative, and it vanishes only when $\abs{\cos\phi}=1$.
\end{proof}

Our third computation is an expansion of the symmetric powers $\Sym^{d-1}(G(w))$ of the matrices of Lemma~\ref{lem:2x2}.

\begin{lemma}\label{lem:expand}
In the notation of Lemma~\ref{lem:2x2} with $a=e^{1/d}$, let $0\le w\le 1/d^2$. Then $\Sym^{d-1}(G(w))$ is upper triangular in the weight basis, with diagonal $D_d$, and
\[
 \Sym^{d-1}(G(w))=D_d+wd^2\,W_d+O(1/d^2),\qquad \|W_d\|=O(1/d),
\]
in operator norm and uniformly in $w$, where $W_d$ is supported on the first superdiagonal (the entries $(i,i+1)$) and does not depend on $w$. In particular, the matrix $\mathcal P_d$ of \eqref{eq:Pd} satisfies $\mathcal P_d=\Sym^{d-1}(G(1/d^2))=D_d+W_d+O(1/d^2)$, and $\mathcal P_d=YD_dY^{-1}$ for an invertible matrix $Y\in M_d$ with $\norm{Y},\norm{Y^{-1}}\le e^{1/2}$.
\end{lemma}
\begin{proof}
Write $G(w)=G(0)+wE_{12}$, where $G(0)=\diag(a,a^{-1})$ and $E_{12}:=\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$, and expand $G(w)^{\otimes(d-1)}$ as a sum of tensor products of copies of $G(0)$ and $wE_{12}$. For $0\le k\le d-1$, let $\Sigma_k$ be the sum of the $\binom{d-1}{k}$ tensor products in which exactly $k$ factors equal $wE_{12}$. As $E_{12}e_2=e_1$ and $E_{12}e_1=0$, every factor $wE_{12}$ turns an $e_2$ into an $e_1$. On $\Sym^{d-1}(\C^2)$, therefore, $\Sigma_k$ sends the $i^{\mathrm{th}}$ vector of the weight basis to a multiple of the $(i-k)^{\mathrm{th}}$ one. In particular, $\Sym^{d-1}(G(w))$ is upper triangular, and its diagonal comes from $\Sigma_0=G(0)^{\otimes(d-1)}$ alone, that is, it equals $\Sym^{d-1}(G(0))=D_d$. Since $\norm{G(0)}=e^{1/d}$, each tensor product in $\Sigma_k$ has norm at most $e\,w^k$, and so
\[
 \norm{\Sigma_k}\le e\binom{d-1}{k}w^k\le\frac{e}{k!\,d^k}\qquad\text{for } w\le 1/d^2.
\]
The term $\Sigma_1$ is $w$ times a matrix that does not depend on $w$, and we write it as $wd^2W_d$. As $\Sigma_1$ maps each vector of the weight basis to a multiple of the previous one, $W_d$ is supported on the first superdiagonal, and the bound $\norm{\Sigma_1}\le e(d-1)w$ gives $\norm{W_d}\le e(d-1)/d^2=O(1/d)$. Summing the bounds on $\norm{\Sigma_k}$ over $k\ge2$ shows that the remaining terms have norm $O(1/d^2)$.

It remains to find $Y$. Let $x:=-1/(2d^2\sinh(1/d))$. The columns of $\left(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\right)$ are eigenvectors of $g_d=G(1/d^2)$ for the eigenvalues $e^{1/d}$ and $e^{-1/d}$, as $(e^{1/d}-e^{-1/d})x=-1/d^2$, so the multiplicativity of $\Sym^{d-1}$ gives $\mathcal P_d=YD_dY^{-1}$ with
\[
 Y:=\Sym^{d-1}\begin{pmatrix}1&x\\0&1\end{pmatrix},\qquad Y^{-1}=\Sym^{d-1}\begin{pmatrix}1&-x\\0&1\end{pmatrix}.
\]
As $\sinh(1/d)\ge1/d$, both $2\times2$ matrices have norm at most $1+\abs{x}\le1+1/(2d)$, and since $\norm{\Sym^{d-1}(B)}\le\norm{B^{\otimes(d-1)}}=\norm{B}^{d-1}$, we get $\norm{Y},\norm{Y^{-1}}\le(1+1/(2d))^{d-1}\le e^{1/2}$.
\end{proof}

We now follow the Aluthge orbit of $\mathcal P_d$.

\begin{lemma}\label{lem:angles}
In the notation of Lemma~\ref{lem:2x2} with $a=e^{1/d}$, let $w_0:=1/d^2$, let $w_{k+1}:=w_k'$, let $\beta_k$ be the angle $\beta$ associated with $w_k$, and let $\theta_k:=\sum_{j<k}\beta_j$. Let $\gamma:=2\alpha(1-\alpha)$, let $\mathcal P_d$ be as in \eqref{eq:Pd}, and let $U_\theta$ be as in Lemma~\ref{lem:trace}. Then we have the following:
\begin{enumerate}
\item[\textup{(a)}] $\D^k(\mathcal P_d)=U_{\theta_k}\,\Sym^{d-1}(G(w_k))\,U_{\theta_k}^*$ for every $k\ge0$;
\item[\textup{(b)}] uniformly for $0\le j\le d^2$, $w_j=\exp\big(-\gamma j/d^2+O(1/d^2)\big)/d^2$ and $\beta_j=(\alpha/2+O(1/d))w_j$;
\item[\textup{(c)}] $\theta_{l_d}\to0$ for every sequence $l_d=o(d^2)$, and $\theta_{d^2}$ converges to a limit $\theta_*$ with $0<\theta_*<\alpha/2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We use induction on $k$, the case $k=0$ being trivial. Since $\D(UYU^*)=U\D(Y)U^*$ for unitary $U$, if $\D^k(G(w_0))=Q_{\theta_k}G(w_k)Q_{\theta_k}^*$, then Lemma~\ref{lem:2x2} gives
\[
 \D^{k+1}(G(w_0))=Q_{\theta_k}Q_{\beta_k}G(w_{k+1})Q_{\beta_k}^*Q_{\theta_k}^*=Q_{\theta_{k+1}}G(w_{k+1})Q_{\theta_{k+1}}^* .
\]
As $\Sym^{d-1}$ is multiplicative and commutes with $\D$, applying it to this identity proves (a).

(b) Fix $0<w\le 1/d^2$. With $a=e^{1/d}$, the equation for $\tau$ in Lemma~\ref{lem:2x2} becomes $\cosh(2\tau)=\cosh(2/d)+w^2/2$, whence $\tau=1/d+O(d^{-3})$. Since $\log\cosh x=x^2/2+O(x^4)$, we find, uniformly in $w$, that
\[
 \log\frac{w'}w=\log\cosh((2\alpha-1)\tau)-\log\cosh \tau=\frac{(2\alpha-1)^2-1}{2}\,\tau^2+O(\tau^4)=-\frac{\gamma}{d^2}+O(d^{-4}).
\]
Turning to the angle, we have $a=1+O(1/d)$ and $\sinh(\alpha \tau)/(\sinh(\alpha \tau)+\sinh((2-\alpha)\tau))=\alpha/2+O(\tau^2)$, and the formula for $\tan\beta$ in Lemma~\ref{lem:2x2} therefore reads $\tan\beta=(\alpha/2+O(1/d))w$. Thus $\beta=(\alpha/2+O(1/d))w$ as well, uniformly in $w$. Since $0<w'\le w$ by the formula for $w'$ in Lemma~\ref{lem:2x2}, all the $w_j$ lie in $(0,1/d^2]$, and (b) follows by iterating the estimate for $\log(w'/w)$ at most $d^2$ times.

(c) By (b), $\theta_k=\sum_{j<k}\beta_j=(\alpha/2+O(1/d))\sum_{j<k}w_j$. For $k=l_d=o(d^2)$, the sum is at most $l_d/d^2$, which tends to $0$. For $k=d^2$, part (b) gives
\[
 \sum_{j<d^2}w_j=\frac1{d^2}\sum_{j<d^2}e^{-\gamma j/d^2}\big(1+O(1/d^2)\big)\longrightarrow\int_0^1e^{-\gamma x}\,dx ,
\]
the middle expression being a Riemann sum for the integral, which lies strictly between $0$ and $1$. Consequently,
\[
 \theta_{d^2}\longrightarrow\theta_*:=\frac\alpha2\int_0^1e^{-\gamma x}\,dx=\frac{1-e^{-\gamma}}{4(1-\alpha)},
\]
and $\theta_*\in(0,\alpha/2)$.
\end{proof}

\begin{proposition}\label{prop:spin}
Let $\theta_*$ be as in Lemma~\ref{lem:angles}, let $b$ be the square root of the limit in Lemma~\ref{lem:trace} for $\phi=\theta_*$, and put $c_\alpha:=b/2$. Then $c_\alpha>0$ depends only on $\alpha$, and for the matrices $\mathcal P_d$ of \eqref{eq:Pd} and every sequence of integers $0\le l_d=o(d^2)$,
\[
 \lim_{d\to\infty}
 \|\D^{d^2}(\mathcal{P}_d)-\D^{l_d}(\mathcal{P}_d)\|_2
 = b .
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:angles}(a), $\D^k(\mathcal P_d)=U_{\theta_k}\Sym^{d-1}(G(w_k))U_{\theta_k}^*$, where all the $w_k$ lie in $(0,1/d^2]$ (see the proof of Lemma~\ref{lem:angles}(b)). Lemma~\ref{lem:expand} then gives $\norm{\Sym^{d-1}(G(w_k))-D_d}=O(1/d)$. Uniformly in $k$, therefore, the iterate $\D^k(\mathcal P_d)$ is within $O(1/d)$ of $U_{\theta_k}D_dU_{\theta_k}^*$ in operator norm, and a fortiori in $L^2$-norm. As the $L^2$-norm is unitarily invariant and $U_{\theta_1}^*U_{\theta_2}=U_{\theta_2-\theta_1}$, we have
\[
 \|U_{\theta_{d^2}}D_dU_{\theta_{d^2}}^*-U_{\theta_{l_d}}D_dU_{\theta_{l_d}}^*\|_2
 =\|U_{\phi_d}D_dU_{\phi_d}^*-D_d\|_2,\qquad \phi_d:=\theta_{d^2}-\theta_{l_d} ,
\]
where $\phi_d\to\theta_*\in(0,\pi/2)$ by Lemma~\ref{lem:angles}(c). The convergence in Lemma~\ref{lem:trace} is uniform in $\phi$ and its limit depends continuously on $\phi$, so the right-hand side tends to $b$. Finally, $b>0$ by Lemma~\ref{lem:trace}, since $\theta_*$ is not a multiple of $\pi$, and $b$ depends only on $\alpha$, as $\theta_*$ does.
\end{proof}

By Lemmas~\ref{lem:trace} and~\ref{lem:angles}, the constant $b$ is given explicitly by
\[
 b^2=\sinh 2-\frac{\sinh(2\cos\theta_*)}{\cos\theta_*},\qquad \theta_*=\frac{1-e^{-2\alpha(1-\alpha)}}{4(1-\alpha)} .
\]
For $\alpha=1/2$, this gives $\theta_*\approx0.197$ and $b\approx0.272$. We have halved $b$ in the definition of $c_\alpha$ only to leave room for the approximations in \S~\ref{sec:limit}.

\begin{remark}\label{rem:modulus}
Proposition~\ref{prop:spin} shows that the convergence in \cite{APS11} is not uniform in the size of the matrix. Let $\mathcal C$ be the class of matrices of the form $YD_dY^{-1}$, for some $d\ge1$ and some $Y\in M_d^\times$ with $\norm{Y},\norm{Y^{-1}}\le e^{1/2}$, which contains every $\mathcal P_d$ by Lemma~\ref{lem:expand}. Taking $l_d=d$ in Proposition~\ref{prop:spin}, we see that for every $\eta\in(0,b)$ and every $N\in\N$, there are $A\in\mathcal C$ and integers $k>n\ge N$ with $\norm{\D^k(A)-\D^n(A)}_2>\eta$.

In fact, the limit $L_d$ of the Aluthge orbit of $\mathcal P_d$ can be identified, and both of these iterates stay far from it. The estimates for $\log(w'/w)$ and for $\beta$ in the proof of Lemma~\ref{lem:angles}(b) hold uniformly for $0<w\le1/d^2$, and hence along the whole orbit, not only up to time $d^2$. Consequently, $w_j=d^{-2}\exp\big(-(\gamma/d^2)(1+O(1/d^2))\,j\big)$ for all $j$, and $\theta_j$ increases to a limit $\theta_\infty^{(d)}$ with
\[
 \theta_\infty^{(d)}=\Big(\frac\alpha2+O(1/d)\Big)\sum_{j\ge0}w_j\longrightarrow\frac{\alpha}{2\gamma}=\frac{1}{4(1-\alpha)}\qquad(d\to\infty).
\]
As $\Sym^{d-1}(G(w_j))\to\Sym^{d-1}(G(0))=D_d$, Lemma~\ref{lem:angles}(a) shows that $L_d=U_{\theta_\infty^{(d)}}D_dU_{\theta_\infty^{(d)}}^*$. For $\phi\in\mathbb R$, let $b(\phi)$ denote the square root of the limit in Lemma~\ref{lem:trace}, so that $b=b(\theta_*)$. Arguing as in the proof of Proposition~\ref{prop:spin}, we get
\[
 \norm{\D^{l_d}(\mathcal P_d)-L_d}_2\longrightarrow b\Big(\frac{1}{4(1-\alpha)}\Big),\qquad
 \norm{\D^{d^2}(\mathcal P_d)-L_d}_2\longrightarrow b\Big(\frac{e^{-\gamma}}{4(1-\alpha)}\Big).
\]
For $\alpha<1-1/(4\pi)$, both arguments of $b(\cdot)$ lie in $(0,\pi)$, and so both limits are positive; for $\alpha=1/2$, they are approximately $0.656$ and $0.414$. For every $\alpha$, at least one of them is positive, as the two arguments differ by $\theta_*\in(0,\pi)$. Thus there is no rate of convergence to the limit that is uniform over $\mathcal C$ either.
\end{remark}

\section{Similarities between Aluthge orbits}\label{sec:sim}

In this section, we compare the Aluthge orbits of two similar matrices $A$ and $P$. If $X_0$ is an invertible matrix with $A=X_0PX_0^{-1}$, then $\D^j(A)$ and $\D^j(P)$ are similar for every $j$, and in \S~\ref{ssec:rec} we construct, recursively in $j$, invertible matrices $X_j$ implementing these similarities, that is, with $\D^j(A)=X_j\D^j(P)X_j^{-1}$. Only the positive part of $X_j$ matters, since $\D^j(A)$ is a unitary conjugate of $B_j^{1/2}\D^j(P)B_j^{-1/2}$, where $B_j:=X_j^*X_j$. The $B_j$ satisfy a recursion of their own, \eqref{eq:Brec}, on which the rest of the paper is based. If $X_l$ is close to a unitary at some time $l$, then from time $l$ on, the Aluthge orbit of $A$ stays $L^2$-close to a fixed unitary conjugate of that of $P$, with an error bound that grows like the square root of the elapsed time (\S~\ref{ssec:unitary}). We then linearize the recursion for the $B_j$ at a positive diagonal matrix (\S~\ref{ssec:lin}), and apply the result to matrices similar to $D_m$ (\S~\ref{ssec:Dm}). These are the tools for \S~\ref{sec:insert}, where our task is to choose $X_0$ so that $X_l$ is very close to a unitary at a suitable time $l$.

\subsection{The similarities and their recursion}\label{ssec:rec}

Let $A,P,X_0$ be invertible matrices with $A=X_0PX_0^{-1}$, and write $A_j:=\D^j(A)$ and $P_j:=\D^j(P)$. We construct, recursively in $j$, invertible matrices $X_j$ with $A_j=X_jP_jX_j^{-1}$. Suppose that such an $X_j$ has been found. As $\D(Y)=|Y|^\alpha Y|Y|^{-\alpha}$ for invertible $Y$, we have $P_j=|P_j|^{-\alpha}P_{j+1}|P_j|^{\alpha}$, and hence
\[
 A_{j+1}=|A_j|^\alpha X_j\,P_j\,X_j^{-1}|A_j|^{-\alpha}
 =\big(|A_j|^\alpha X_j|P_j|^{-\alpha}\big)\,P_{j+1}\,\big(|A_j|^\alpha X_j|P_j|^{-\alpha}\big)^{-1}.
\]
This leads us to define, recursively,
\begin{equation}\label{eq:similarity}
 X_{j+1}:=|A_j|^\alpha X_j|P_j|^{-\alpha},\qquad B_j:=X_j^*X_j .
\end{equation}
By Proposition~\ref{prop:recursion}(a) below, $A_j=X_jP_jX_j^{-1}$ for every $j$, that is, $X_j$ implements the similarity of $P_j$ to $A_j$. We call the $X_j$ the \emph{implementing similarities} of the Aluthge orbits of $A$ and $P$, starting from $X_0$. In \S~\ref{ssec:Dm}, $P$ will be $D_m$, whose Aluthge orbit is constant. In \S~\ref{sec:insert}, $P$ will be $\mathcal P_d$, and the role of $A$ will be played by the matrix $A^{(d)}$ constructed there (the letter $A$ then denotes the given matrix in $M_m$).

Let $X_j=V_jB_j^{1/2}$ be the polar decomposition of $X_j$, with $V_j$ unitary. Then $A_j=V_j\big(B_j^{1/2}P_jB_j^{-1/2}\big)V_j^*$, so $A_j$ differs from a unitary conjugate of $P_j$ only through the positive part $B_j^{1/2}$ of $X_j$, and we follow $B_j$ rather than $X_j$. As we show in Proposition~\ref{prop:recursion}, $B_{j+1}$ depends only on $P_j$ and $B_j$, since the unitary part $V_j$ drops out. To write down this dependence, we use the weighted geometric mean of $B,B'\in M_d^+$,
\[
 B\#_\alpha B':=B^{1/2}(B^{-1/2}B'B^{-1/2})^\alpha B^{1/2}
 =\frac{\sin(\pi\alpha)}{\pi}
 \int_0^\infty t^{\alpha-1}(B^{-1}+tB'^{-1})^{-1}\,dt .
\] (The integral formula follows from the scalar formula for $x^\alpha$ after factoring out $B^{1/2}$.) It is clear from the integral formula that $\#_\alpha$ is covariant under congruence, i.e.,
\[
 (X^*BX)\#_\alpha(X^*B'X)=X^*(B\#_\alpha B')X \qquad\text{for invertible } X.
\]
In terms of this mean, we define $\F\colon M_d^\times\times M_d^+\to M_d^+$ by
\begin{equation}\label{eq:rec}
 \F(P,B):=|P|^{-\alpha}(B\#_\alpha P^*BP)|P|^{-\alpha} .
\end{equation}

\begin{proposition}[The recursion for $B_j$]\label{prop:recursion}
Let $A$, $P$ and $X_0$ be invertible matrices with $A=X_0PX_0^{-1}$, let $X_j$ and $B_j$ be as in \eqref{eq:similarity}, and let $\F$ be as in \eqref{eq:rec}. Then the following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] $A_j=X_jP_jX_j^{-1}$ for every $j$. In other words, the diagram
\[
\begin{tikzcd}[column sep=large, row sep=large]
A_j \arrow[r,"\D"] & A_{j+1} \\
P_j \arrow[r,"\D"] \arrow[u,"\operatorname{Ad}X_j"] & P_{j+1} \arrow[u,"\operatorname{Ad}X_{j+1}"']
\end{tikzcd}
\qquad \operatorname{Ad}X\colon M_d\to M_d,\ \ \operatorname{Ad}X(Y):=XYX^{-1},
\]
commutes.
\item[\textup{(b)}] For every $j$,
\begin{equation}\label{eq:Brec}
 B_{j+1}=\F(P_j,B_j)=|P_j|^{-\alpha}\big(B_j\#_\alpha P_j^*B_jP_j\big)|P_j|^{-\alpha}.
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
(a) The computation preceding \eqref{eq:similarity} shows that if $A_j=X_jP_jX_j^{-1}$, then $A_{j+1}=X_{j+1}P_{j+1}X_{j+1}^{-1}$. The assertion now follows by induction on $j$.

(b) Let $X_j=V_jB_j^{1/2}$ be the polar decomposition of $X_j$, with $V_j$ unitary. By (a), $A_jX_j=X_jP_j$, and so
\[
 A_j^*A_j=X_j^{-*}P_j^*B_jP_jX_j^{-1}=V_j\,B_j^{-1/2}(P_j^*B_jP_j)B_j^{-1/2}\,V_j^* .
\]
As $(V_jYV_j^*)^\alpha=V_jY^\alpha V_j^*$ for positive $Y$, it follows that
\[
 X_j^*(A_j^*A_j)^\alpha X_j=B_j^{1/2}\big(B_j^{-1/2}(P_j^*B_jP_j)B_j^{-1/2}\big)^\alpha B_j^{1/2}=B_j\#_\alpha(P_j^*B_jP_j).
\]
Finally, by \eqref{eq:similarity}, we have
\[
 B_{j+1}=X_{j+1}^*X_{j+1}=|P_j|^{-\alpha}X_j^*(A_j^*A_j)^\alpha X_j|P_j|^{-\alpha},
\]
and substituting the previous identity, we arrive at \eqref{eq:Brec}.
\end{proof}

We will also need the following two properties of $\F$. In view of Proposition~\ref{prop:recursion}(b), the identity $\F(P,I)=I$ below may be interpreted as saying that a unitary similarity remains unitary.

\begin{lemma}\label{lem:Fprops}
Let $\F$ be as in \eqref{eq:rec}. Then the following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] $\F(P,I)=I$ for every invertible $P$, and $\F(P,\cdot)$ is monotone and homogeneous.
\item[\textup{(b)}] Let $A$, $P$, $X_0$, $X_j$ and $B_j$ be as in Proposition~\ref{prop:recursion}. If $\mu I\le B_0\le \nu I$ with $\mu>0$, then $\mu I\le B_j\le \nu I$, $\norm{X_j}\le \nu^{1/2}$ and $\norm{X_j^{-1}}\le \mu^{-1/2}$ for every $j$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Multiplying $I\#_\alpha P^*P=(P^*P)^\alpha=\abs{P}^{2\alpha}$ on both sides by $\abs{P}^{-\alpha}$, we get $\F(P,I)=I$. As inversion reverses the order on positive invertible matrices, the integral formula shows that $\#_\alpha$ is monotone in each variable. It is clearly homogeneous of degree one as well, that is, $(\lambda B)\#_\alpha(\lambda B')=\lambda(B\#_\alpha B')$ for $\lambda>0$. Both arguments of the mean in $\F(P,B)$ are monotone and homogeneous in $B$, and hence so is $\F(P,\cdot)$.

(b) From Proposition~\ref{prop:recursion}(b) and part (a), we see that $\mu I\le B_j\le \nu I$ implies $\mu I=\F(P_j,\mu I)\le B_{j+1}\le\F(P_j,\nu I)=\nu I$, and the first assertion follows by induction. The bounds on $X_j$ and $X_j^{-1}$ then follow from $B_j=X_j^*X_j$.
\end{proof}

\subsection{Similarities close to unitaries}\label{ssec:unitary}

Our main goal here is to show that if $B_l$ is close to $I$, then $X_j$ is almost constant for a long time after $l$. The proof rests on the quantity
\[
    \norm{X_j}_2^2+\norm{X_j^{-1}}_2^2-2=\tr\big((B_j-I)^2B_j^{-1}\big),
\]
which vanishes exactly when $X_j$ is unitary. It plays the role of a Lyapunov function for the recursion: it does not increase with $j$, and its decrease from $j$ to $j+1$ dominates a constant multiple of $\norm{X_{j+1}-X_j}_2^2$.

\begin{proposition}\label{prop:energy}
Let $A$, $P$ and $X_0$ be invertible matrices with $A=X_0PX_0^{-1}$,
and let $X_j$ and $B_j$ be as in \eqref{eq:similarity}. If $B_0\ge\mu I$ with $\mu>0$, then for every $l \ge 0$,
\[
 \sum_{j\ge l}\|X_{j+1}-X_j\|_2^2\le C_\alpha^2\,\mu^{-1}\|B_l-I\|_2^2 ,
\]
where $C_\alpha$ depends only on $\alpha$ (and not on the dimension). Consequently, for $k \ge l$, we have
\[
 \|X_k-X_l\|_2\le C_\alpha ((k-l)/\mu)^{1/2}\|B_l-I\|_2 .
\]
\end{proposition}
\begin{proof}
Fix $j$, let $d$ be the size of the matrices, and regard $M_d$ as a Hilbert space with the inner product $\ip{\cdot}{\cdot}_2$. The linear map $\mathcal L\colon M_d\to M_d$, $\mathcal L(H):=|A_j|\,H\,|P_j|^{-1}$, is the product of two commuting positive operators on $M_d$, namely left multiplication by $|A_j|$ and right multiplication by $|P_j|^{-1}$, and is therefore positive. From $A_jX_j=X_jP_j$ and the polar decompositions $A_j=V_{A_j}|A_j|$, $P_j=V_{P_j}|P_j|$, we get $\mathcal LX_j=V_{A_j}^*X_jV_{P_j}$, and thus $\|\mathcal LX_j\|_2=\|X_j\|_2$. Next, the function $f\colon[0,\infty)\to\mathbb R$ given below satisfies, for some constant $c_0>0$,
\[
 f(x):=1-\alpha+\alpha x^2-x^{2\alpha}\ge c_0(x-1)^2 \ge c_0(x^\alpha-1)^2 .
\]
Indeed, by the weighted arithmetic-geometric mean inequality, $f\ge0$ with equality only at $x=1$, while $f(x)/(x-1)^2$ tends to $2\alpha(1-\alpha)$ at $1$ and to $\alpha$ at $\infty$. Since $X_{j+1}=\mathcal L^\alpha X_j$ and $\ip{\mathcal L^2X_j}{X_j}_2=\norm{\mathcal LX_j}_2^2=\norm{X_j}_2^2$, the spectral theorem for $\mathcal L$ yields
\[
 \|X_j\|_2^2-\|X_{j+1}\|_2^2
 =\ip{f(\mathcal L)X_j}{X_j}_2
 \ge c_0\|(\mathcal L-I)X_j\|_2^2
 \ge c_0\|X_{j+1}-X_j\|_2^2 .
\]
The same reasoning, applied to $X_{j+1}^{-1}=|P_j|^\alpha X_j^{-1}|A_j|^{-\alpha}$ and the map $M_d\to M_d$, $H\mapsto|P_j|\,H\,|A_j|^{-1}$, in place of $\mathcal L$, shows that $\norm{X_j^{-1}}_2^2-\norm{X_{j+1}^{-1}}_2^2\ge0$. Now set
\[
 \mathcal Q_j:=\|X_j\|_2^2+\|X_j^{-1}\|_2^2-2
 =\tr(B_j)+\tr(B_j^{-1})-2
 =\tr\big((B_j-I)^2B_j^{-1}\big)\le \mu^{-1}\|B_j-I\|_2^2 ,
\]
where we have used $\tr(X_j^{-*}X_j^{-1})=\tr\big((X_jX_j^*)^{-1}\big)=\tr(B_j^{-1})$ and the bound $B_j\ge\mu I$ of Lemma~\ref{lem:Fprops}(b). In particular, $\mathcal Q_j\ge0$, and the two estimates above combine to give $\mathcal Q_j-\mathcal Q_{j+1}\ge c_0\|X_{j+1}-X_j\|_2^2$. Summing over $j\ge l$, we arrive at
\[
 \sum_{j\ge l}\|X_{j+1}-X_j\|_2^2\le c_0^{-1}\mathcal Q_l\le c_0^{-1}\mu^{-1}\|B_l-I\|_2^2 ,
\]
which is the first claim with $C_\alpha=c_0^{-1/2}$. The second claim follows from the first by the Cauchy--Schwarz inequality (see Remark~\ref{rem:sharp} for the sharpness of the factor $(k-l)^{1/2}$).
\end{proof}

In terms of the Aluthge orbits themselves, Proposition~\ref{prop:energy} says the following.

\begin{corollary}\label{cor:track}
Let $A$, $P$ and $X_0$ be invertible matrices with $A=X_0PX_0^{-1}$, let $X_j$ and $B_j$ be as in \eqref{eq:similarity}, and suppose that $B_0\ge\mu I$ with $\mu>0$. Let $l\ge0$, and let $X_l=V_lB_l^{1/2}$ be the polar decomposition of $X_l$, with $V_l$ unitary. Then, for every $k\ge l$,
\[
 \norm{\D^k(A)-V_l\D^k(P)V_l^*}_2\le 2\norm{P}\mu^{-1/2}\big(1+C_\alpha((k-l)/\mu)^{1/2}\big)\norm{B_l-I}_2 ,
\]
where $C_\alpha$ is the constant of Proposition~\ref{prop:energy}.
\end{corollary}
\begin{proof}
As $\abs{x^{1/2}-1}\le\abs{x-1}$ for $x\ge0$, we have $\norm{X_l-V_l}_2=\norm{B_l^{1/2}-I}_2\le\norm{B_l-I}_2$, and together with Proposition~\ref{prop:energy}, this gives
\[
 \norm{X_k-V_l}_2\le\big(1+C_\alpha((k-l)/\mu)^{1/2}\big)\norm{B_l-I}_2 .
\]
By Proposition~\ref{prop:recursion}(a), $\D^k(A)=X_kP_kX_k^{-1}$. For invertible $X$, unitary $V$ and any $Q$, we have
\[
 XQX^{-1}-VQV^*=(X-V)QX^{-1}+VQX^{-1}(V-X)V^* .
\]
We apply this with $X=X_k$, $V=V_l$ and $Q=P_k$, and use $\norm{X_k^{-1}}\le\mu^{-1/2}$ (Lemma~\ref{lem:Fprops}(b), with $\nu:=\norm{B_0}$) and $\norm{P_k}\le\norm{P}$ (which holds as $\norm{\D(Q)}\le\norm{|Q|^\alpha}\norm{|Q|^{1-\alpha}}=\norm{Q}$ for every $Q$), and the assertion follows.
\end{proof}

\subsection{Linearizing the recursion at a diagonal matrix}\label{ssec:lin}

In \S~\ref{sec:insert}, the matrix $P_j$ will be close to the positive diagonal matrix $D=D_d$, and $B_j$ will be close to $I$. Since $\D(D)=D$ and $\F(D,I)=I$, the pair $(D,I)$ is a fixed point of the recursion \eqref{eq:Brec}, and by \emph{linearizing} the recursion about it, we mean replacing $\F$ by its first-order Taylor expansion at $(D,I)$,
\[
    B_{j+1}-I = \partial_B\F(D,I)[B_j-I] + \partial_P\F(D,I)[P_j-D] + (\text{terms quadratic in } B_j-I \text{ and } P_j-D).
\]
Both derivatives can be computed explicitly (see Lemma~\ref{lem:mult}). The derivative in $P$ vanishes, as $\F(P,I)=I$ for every $P$. The derivative in $B$ is a \emph{Schur multiplier}, a map that multiplies each entry of a matrix by a fixed scalar. Here the $(i,i')$ entry of $B_j-I$ is multiplied by a number in $(0,1]$ that depends only on the ratio of the $i^{\mathrm{th}}$ and $i'^{\mathrm{th}}$ diagonal entries of $D$, and that decreases as this ratio moves away from $1$. To first order, then, each entry of $B_j-I$ evolves on its own. The diagonal entries stay fixed, while the off-diagonal ones decay geometrically, and slowly when the two diagonal entries of $D$ are close. The quadratic terms are bounded independently of $d$ (Lemma~\ref{lem:deriv}).

Since $\F$ involves adjoints, we differentiate over the reals. For a differentiable map $g$ on an open subset of a finite-dimensional real vector space, we denote its first and second derivatives at $Q$ by $\partial g(Q)[H]$ and $\partial^2 g(Q)[H,H']$. In the case of $\F$, the directions are the pairs $H=(H_P,H_B)$ with $H_P\in M_d$ and $H_B\in M_d^{\mathrm{sa}}$, the partial derivatives are real-linear maps $\partial_P\F(P,B)\colon M_d\to M_d^{\mathrm{sa}}$ and $\partial_B\F(P,B)\colon M_d^{\mathrm{sa}}\to M_d^{\mathrm{sa}}$, and $\partial\F(P,B)[H]=\partial_P\F(P,B)[H_P]+\partial_B\F(P,B)[H_B]$.

\begin{lemma}\label{lem:deriv}
Let $\omega\ge1$ and let $\mathcal N_\omega\subseteq M_d^\times\times M_d^+$ be the set of pairs $(P,B)$ with
$\|P\|,\|P^{-1}\|,\|B\|,\|B^{-1}\|\le \omega$. There is $C=C(\omega,\alpha)$,
independent of $d$, such that for all $(P,B)\in\mathcal N_\omega$ and all directions $H,H'\in M_d\times M_d^{\mathrm{sa}}$, the first and second
derivatives of the map $\F$ of \eqref{eq:rec} at $(P,B)$ satisfy
\begin{gather*}
 \|\partial\F(P,B)[H]\|\le C\|H\|,\qquad \|\partial\F(P,B)[H]\|_2\le C\|H\|_2,\\
 \|\partial^2\F(P,B)[H,H']\|\le C\|H\|\|H'\|,\qquad \|\partial^2\F(P,B)[H,H']\|_2\le C\|H\|\|H'\|_2 ,
\end{gather*}
where $\norm{H}:=\max(\norm{H_P},\norm{H_B})$ and $\norm{H}_2:=\max(\norm{H_P}_2,\norm{H_B}_2)$ for $H=(H_P,H_B)$.
\end{lemma}
\begin{proof}
To begin with, consider a power $Q^\sigma$, where $0<\sigma<1$ and $Q$ is a positive matrix with $\mu I\le Q\le \nu I$ for some $0<\mu<\nu$, and put $R_t:=(Q+tI)^{-1}$. The resolvent formulas
\[
 Q^\sigma=\frac{\sin\pi\sigma}{\pi}\int_0^\infty t^{\sigma-1}QR_t\,dt,\qquad
 \partial(Q^\sigma)[H]=\frac{\sin\pi\sigma}{\pi}\int_0^\infty t^\sigma R_tH R_t\,dt
\]
yield, upon one more differentiation,
\[
 \partial^2(Q^\sigma)[H,H']=-\frac{\sin\pi\sigma}{\pi}\int_0^\infty t^\sigma
 (R_tH R_tH'R_t+R_tH'R_tH R_t)\,dt .
\]
Since $\|R_t\|\le(\mu+t)^{-1}$, these integrals converge, with bounds in terms of $\mu$, $\nu$ and $\sigma$ alone, irrespective of the dimension. The same bounds hold with one direction measured in the $L^2$-norm, as $\|Y_1H Y_2\|_2\le\|Y_1\|\|H\|_2\|Y_2\|$, and inverses are handled by means of the formula $\partial(Q^{-1})[H]=-Q^{-1}H Q^{-1}$. On $\mathcal N_\omega$, the positive matrices to which $\F$ applies powers, namely $B$, $P^*P$ and $B^{-1/2}P^*BPB^{-1/2}$, have spectra in an interval $[\mu,\nu]$ depending only on $\omega$, and the four bounds follow from the product rule.
\end{proof}

Lemma~\ref{lem:deriv} will be used through Taylor's formula with remainder, along segments joining two points of $\mathcal N_\omega$ at operator-norm distance $o(1)$. For large $d$, such segments lie in $\mathcal N_{2\omega}$, where the bounds hold with the constant $C(2\omega,\alpha)$.

\begin{lemma}\label{lem:mult}
Let $D=\diag(\lambda_i)\in M_d$ be a positive diagonal matrix, and let $\mathcal M_D:=\partial_B\F(D,I)\colon M_d^{\mathrm{sa}}\to M_d^{\mathrm{sa}}$ be the partial derivative in $B$ at $(D,I)$ of the map $\F$ of \eqref{eq:rec}. Then we have the following:
\begin{enumerate}
\item[\textup{(a)}] $\mathcal M_D$ is the restriction to $M_d^{\mathrm{sa}}$ of the Schur multiplier
\begin{equation}\label{eq:mult}
 (\mathcal M_D H)_{ii'}=
 \frac{x^\alpha y^{1-\alpha}+y^\alpha x^{1-\alpha}}{x+y}\,H_{ii'}
 =\frac{\cosh((2\alpha-1)z)}{\cosh z}\,H_{ii'},\qquad x=\lambda_i,\ y=\lambda_{i'},\ z=\tfrac12\log\frac xy .
\end{equation}
\item[\textup{(b)}] The multiplier is $1$ for $x=y$ and less than $1$ otherwise. Hence $\mathcal M_D$ fixes the self-adjoint diagonal matrices and is a contraction in $L^2$-norm.
\item[\textup{(c)}] $\mathcal M_D$ is a contraction in operator norm.
\item[\textup{(d)}] $\partial_P\F(D,I)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We first record a divided-difference formula. Let $0<\sigma<1$, let $f\colon(0,\infty)\to\mathbb R$ be the power $f(u)=u^\sigma$, applied to positive invertible matrices by functional calculus, and let $f^{[1]}$ be its divided difference, that is, $f^{[1]}(u,v):=(f(u)-f(v))/(u-v)$ for $u\ne v$ and $f^{[1]}(u,u):=f'(u)$. Then, for a positive diagonal matrix $Q=\diag(\lambda_i)$,
\[
 \big(\partial f(Q)[H]\big)_{ii'}=f^{[1]}(\lambda_i,\lambda_{i'})\,H_{ii'} ,
\]
whether or not $\lambda_i=\lambda_{i'}$. Indeed, $(Q+tI)^{-1}$ is diagonal, and the resolvent formula for $\partial(Q^\sigma)$ in the proof of Lemma~\ref{lem:deriv} exhibits the left-hand side as $H_{ii'}$ times $\frac{\sin\pi\sigma}{\pi}\int_0^\infty t^\sigma(\lambda_i+t)^{-1}(\lambda_{i'}+t)^{-1}\,dt$, an integral that equals $f^{[1]}(\lambda_i,\lambda_{i'})$ by the scalar case of the same formulas. Now we write
\[
 \F(D,B)=D^{-\alpha}\,B^{1/2}\,\Phi(B)^\alpha\,B^{1/2}D^{-\alpha},\qquad \Phi(B):=B^{-1/2}DBDB^{-1/2},
\]
with $\Phi\colon M_d^+\to M_d^+$, and differentiate at $B=I$ in the direction $H$ by the product rule. For the middle factor, note that $\Phi(I)=D^2$ and
\[
 \big(\partial\Phi(I)[H]\big)_{ii'}=\Big(-\frac{x^2+y^2}{2}+xy\Big)H_{ii'}=-\frac{(x-y)^2}{2}\,H_{ii'},
\]
and the divided-difference formula, for $f(u)=u^\alpha$, shows that the $\alpha^{\mathrm{th}}$ power at $D^2$ multiplies these entries by $f^{[1]}(x^2,y^2)$. For the outer factors $B^{1/2}$, we keep $\Phi(I)^\alpha=D^{2\alpha}$ fixed and find that
\[
 \Big(\frac{d}{dt}\Big|_{t=0}(I+tH)^{1/2}D^{2\alpha}(I+tH)^{1/2}\Big)_{ii'}=\frac{x^{2\alpha}+y^{2\alpha}}{2}\,H_{ii'}.
\]
Adding the two contributions, we get
\[
 \frac{x^{2\alpha}+y^{2\alpha}}{2}-\frac{(x-y)^2}{2}\,f^{[1]}(x^2,y^2)
 =\frac{x^{2\alpha}y+xy^{2\alpha}}{x+y}.
\]
This identity is a direct computation for $x\ne y$, while for $x=y$, the second term on the left vanishes and both sides equal $x^{2\alpha}$. Dividing by $(xy)^\alpha$ to account for the factors $D^{-\alpha}$, we arrive at the first expression in \eqref{eq:mult}, and the second one follows upon writing $x=e^z\sqrt{xy}$ and $y=e^{-z}\sqrt{xy}$.

(b) As $|2\alpha-1|<1$, we have $\cosh((2\alpha-1)z)<\cosh z$ for $z\ne0$. Moreover, a Schur multiplier by scalars of modulus at most one is an $L^2$-contraction.

(c) By the monotonicity and homogeneity of $\F$ in $B$ (Lemma~\ref{lem:Fprops}(a)), $\mathcal M_D$ is positive and unital. Thus $-\norm{H}I\le H\le\norm{H}I$ implies $-\norm{H}I\le\mathcal M_DH\le\norm{H}I$.

(d) This follows by differentiating the identity $\F(P,I)=I$ of Lemma~\ref{lem:Fprops}(a) in $P$.
\end{proof}

In the case of $2\times2$ matrices, the linearization can be checked against the exact formula of Lemma~\ref{lem:2x2}. Let $a>1$, $D:=\diag(a,a^{-1})$ and $z:=\log a$. Here the linearization predicts that each step multiplies the off-diagonal entry of $B_j-I$ by the number $\cosh((2\alpha-1)z)/\cosh z$ of \eqref{eq:mult}. For $w\ne0$, let $w_0:=w$ and $w_{j+1}:=w_j'$, define $\theta_j$ as in Lemma~\ref{lem:angles}, with this value of $a$, and put $h_j:=w_j/(a^{-1}-a)$. The columns of $X_0:=\left(\begin{smallmatrix}1&h_0\\0&1\end{smallmatrix}\right)$ are eigenvectors of $G(w)$, that is, $G(w)=X_0DX_0^{-1}$, and we consider the implementing similarities of the Aluthge orbit of $G(w)$ and the constant Aluthge orbit of $D$, starting from this $X_0$. Iterating Lemma~\ref{lem:2x2} as in the proof of Lemma~\ref{lem:angles}(a) gives $\D^j(G(w))=Q_{\theta_j}G(w_j)Q_{\theta_j}^*$. By Proposition~\ref{prop:recursion}(a), the columns of $Q_{\theta_j}^*X_j$ are thus eigenvectors of $G(w_j)$ for the eigenvalues $a$ and $a^{-1}$, that is,
\[
 Q_{\theta_j}^*X_j=\begin{pmatrix}c_1&c_2h_j\\0&c_2\end{pmatrix}
\]
for some real numbers $c_1,c_2$ (all the matrices involved are real). Since $\det\abs{\D^j(G(w))}=\abs{\det G(w)}=1=\det D$, the definition \eqref{eq:similarity} gives $\det X_{j+1}=\det X_j$, whence $c_1c_2=\det X_0=1$. The off-diagonal entry of $B_j=X_j^*X_j$ is therefore exactly $h_j$, and by Lemma~\ref{lem:2x2}, each step multiplies it by
\[
 \frac{w_{j+1}}{w_j}=\frac{\cosh((2\alpha-1)\tau_j)}{\cosh \tau_j},\qquad\text{where }\ \cosh(2\tau_j)=\cosh(2z)+\frac{w_j^2}{2}.
\]
As $\tau_j\to z$ when $w_j\to0$, this factor tends to the multiplier in \eqref{eq:mult}, just as the linearization predicts. For $a=e^{1/d}$ and $0<w\le1/d^2$, the factor is $1-\gamma/d^2+O(d^{-4})$, where $\gamma=2\alpha(1-\alpha)$; this accounts for the slow decay of $w_j$ in Lemma~\ref{lem:angles}(b).

\begin{remark}\label{rem:sharp}
The same example shows that the factor $(k-l)^{1/2}$ in Proposition~\ref{prop:energy} cannot be replaced by a function of $k-l$ of smaller order. Take $a=e^{1/d}$ and $w=1/d^2$, so that $G(w)=g_d$, and let $l=0$ and $k=d^2$. Then $\abs{h_0}\le1/(2d)$, and $B_0-I=\left(\begin{smallmatrix}0&h_0\\h_0&h_0^2\end{smallmatrix}\right)$ has norm $O(1/d)$. By Lemma~\ref{lem:Fprops}(b), applied with $\mu,\nu=1+O(1/d)$, we have $\norm{B_j-I}=O(1/d)$ for all $j$. Consider the upper triangular matrix $T_j:=Q_{\theta_j}^*X_j$ displayed above, for which $c_1c_2=1$ and $T_j^*T_j=B_j$. Comparing the $(1,1)$ entries, we see that $c_1^2=1+O(1/d)$, and as $\abs{h_j}\le\abs{h_0}$, it follows that $T_j=\pm I+O(1/d)$. Thus $X_0=I+O(1/d)$ and $X_{d^2}=\pm Q_{\theta_{d^2}}+O(1/d)$, where $\theta_{d^2}\to\theta_*\in(0,\pi/2)$ by Lemma~\ref{lem:angles}(c). Keeping in mind that $\norm{Q_\theta-I}_2=2\sin(\theta/2)$ and $\norm{Q_\theta+I}_2=2\cos(\theta/2)$, we conclude that
\[
 \norm{X_{d^2}-X_0}_2\ge2\sin(\theta_*/2)-o(1),\qquad\text{whereas}\qquad \norm{B_0-I}_2=O(1/d)=O\big((k-l)^{-1/2}\big).
\]
In other words, an $L^2$-deviation of order $1/d$ from the unitaries, in an entry joining two eigenvalues whose ratio is $e^{2/d}$, turns the implementing similarity through an angle bounded away from $0$ over $d^2$ steps. The same mechanism lies behind the slow Aluthge orbit of $\mathcal P_d$. As Corollary~\ref{cor:track} controls the orbits through the implementing similarities themselves, this also explains why we aim for $\norm{B_l-I}_2=o(1/d)$ in \S~\ref{sec:insert}.

In this example, however, the iterates $Q_{\theta_k}G(w_k)Q_{\theta_k}^*$ themselves stay within $O(1/d)$ of $D$ in operator norm for every $k$, as $G(w_k)-D=O(1/d^2)$ and $D-I=O(1/d)$, and so the left-hand side of the inequality in Corollary~\ref{cor:track} is $O(1/d)$ here. Thus the example shows that the factor $(k-l)^{1/2}$ is needed in Proposition~\ref{prop:energy}, but not that it is needed in Corollary~\ref{cor:track}.
\end{remark}

\subsection{Matrices similar to \texorpdfstring{$D_m$}{Dm}}\label{ssec:Dm}

Let $A=SD_mS^{-1}$ be a matrix similar to $D_m$, and consider the implementing similarities of the Aluthge orbit of $A$ and the constant Aluthge orbit of $D_m$, starting from $X_0=S$. By Proposition~\ref{prop:recursion}(b), the matrices $B_j$ are then given by
\begin{equation}\label{eq:B0}
 B_0^0:=S^*S,\qquad B_{j+1}^0:=\F(D_m,B_j^0).
\end{equation}
Every positive diagonal matrix is a fixed point of $\F(D_m,\cdot)$. This reflects our freedom to rescale the columns of $S$, which does not change $A$. Moreover, by Lemma~\ref{lem:mult}, the derivative of $\F(D_m,\cdot)$ at $I$ is the identity on the diagonal matrices and a strict contraction on the self-adjoint matrices with zero diagonal. After a suitable rescaling of the columns of $S$, we can therefore make $B_j^0$ converge to $I$ at a geometric rate. The result is closely related to the convergence theorems of \cite{APS07,APS08} for diagonalizable matrices; we include a short proof, as we need this particular normalization of $S$.

\begin{proposition}\label{prop:old}
Let $A=SD_mS^{-1}$ be a matrix similar to $D_m$, and let $B_j^0$ be as in \eqref{eq:B0}. After the columns of $S$ are rescaled by suitable positive numbers, $\|B_j^0-I\|\le C\rho^j$ for all $j$, where $0<\rho<1$ depends only on $m$ and $\alpha$, and $C$ depends on $A$ and on the chosen rescaling.
\end{proposition}
\begin{proof}
To begin with, we show that the cluster points of $(B_j^0)$ are positive diagonal matrices. By Lemma~\ref{lem:Fprops}(b), the $B_j^0$ lie in a compact set of positive invertible matrices, and the $X_j$ and $X_j^{-1}$ are uniformly bounded. Proposition~\ref{prop:energy} gives $X_{j+1}-X_j\to0$, that is, $(\mathcal L^\alpha-I)X_j\to0$ in the notation of its proof. The $|A_j|$, being conjugates of $D_m$ by uniformly bounded similarities, are bounded above and below. The spectrum of $\mathcal L$ thus stays in a fixed compact subset of $(0,\infty)$, on which $x-1$ is a bounded multiple of $x^\alpha-1$. Therefore $(\mathcal L-I)X_j\to0$ as well, that is, $|A_j|X_j-X_jD_m\to0$. Multiplying on the left by $X_j^*$, we get $X_j^*|A_j|X_j-B_j^0D_m\to0$. Here $X_j^*|A_j|X_j$ is self-adjoint, and subtracting the adjoint of this relation yields $[B_j^0,D_m]\to0$. As $D_m$ has distinct diagonal entries, every cluster point of $(B_j^0)$ commutes with $D_m$, and so is diagonal. Fix such a cluster point $D'$, and replace $S$ by $SD'^{-1/2}$ (this does not change $A$, as $D'$ commutes with $D_m$). By congruence covariance, $\F(D_m,D'^{-1/2}BD'^{-1/2})=D'^{-1/2}\F(D_m,B)D'^{-1/2}$ for positive diagonal $D'$. Hence $B_j^0$ is replaced by $D'^{-1/2}B_j^0D'^{-1/2}$ for every $j$, and $I$ is now a cluster point.

Next we proceed to show that $(B_j^0)$ converges geometrically once it gets close to $I$. Let $\mathbb E_{\mathrm{diag}}\colon M_m\to M_m$ be the projection that keeps the diagonal entries and replaces the others by $0$. By Lemma~\ref{lem:mult}(b), the derivative $\mathcal M_{D_m}$ of $\F(D_m,\cdot)$ at $I$ acts as the identity on the self-adjoint diagonal matrices and has $L^2$-norm $q<1$ on the self-adjoint matrices with zero diagonal. As noted before the proposition, $\F(D_m,\cdot)$ fixes every positive diagonal matrix $D'$ (indeed, $D'\#_\alpha D_mD'D_m=D'D_m^{2\alpha}$). In fact, its derivative at $D'$ is $\mathcal M_{D_m}$ as well. To see this, note that $\F(D_m,D'^{1/2}CD'^{1/2})=D'^{1/2}\F(D_m,C)D'^{1/2}$ for every $C\in M_m^+$, by congruence covariance. Differentiating at $C=I$, we find that the derivative at $D'$ maps $H$ to $D'^{1/2}\mathcal M_{D_m}(D'^{-1/2}HD'^{-1/2})D'^{1/2}$, which equals $\mathcal M_{D_m}H$, as Schur multipliers commute. Thus $\F(D_m,\mathbb E_{\mathrm{diag}}B)=\mathbb E_{\mathrm{diag}}B$, and the first-order term of $\F(D_m,\cdot)$ at $\mathbb E_{\mathrm{diag}}B$ in the direction $(1-\mathbb E_{\mathrm{diag}})B$ has zero diagonal and $L^2$-norm at most $q\|(1-\mathbb E_{\mathrm{diag}})B\|_2$. Using Taylor's formula at $\mathbb E_{\mathrm{diag}}B$, the second-derivative bound of Lemma~\ref{lem:deriv} and the equivalence of norms on $M_m$, we then have, for $B$ near $I$,
\begin{gather*}
 \|(1-\mathbb E_{\mathrm{diag}})\F(D_m,B)\|_2\le q'\|(1-\mathbb E_{\mathrm{diag}})B\|_2,\\
 \|\mathbb E_{\mathrm{diag}}\F(D_m,B)-\mathbb E_{\mathrm{diag}}B\|_2
 \le C\|(1-\mathbb E_{\mathrm{diag}})B\|_2^2 ,
\end{gather*}
where $q'\in(q,1)$ is fixed; these estimates hold, with a constant $C$, as long as $\eta:=\|(1-\mathbb E_{\mathrm{diag}})B\|_2$ and $\zeta:=\|\mathbb E_{\mathrm{diag}}B-I\|_2$ do not exceed some $\varepsilon>0$. Let $\eta_j:=\|(1-\mathbb E_{\mathrm{diag}})B_j^0\|_2$ and $\zeta_j:=\|\mathbb E_{\mathrm{diag}}B_j^0-I\|_2$, and choose $\delta\le\varepsilon$ small enough that $\delta+C\delta^2/(1-q'^2)\le\varepsilon$. As $I$ is a cluster point, there is some $j_0$ with $\eta_{j_0},\zeta_{j_0}\le\delta$. Suppose that $\eta_i,\zeta_i\le\varepsilon$ for $j_0\le i<j$. Then by the first estimate, $\eta_i\le(q')^{i-j_0}\delta$ for $j_0\le i\le j$, and by the second,
\[
 \|\mathbb E_{\mathrm{diag}}B_{i+1}^0-\mathbb E_{\mathrm{diag}}B_i^0\|_2\le C\eta_i^2\le C(q')^{2(i-j_0)}\delta^2
 \qquad(j_0\le i<j),
\]
whence $\zeta_j\le\delta+C\delta^2/(1-q'^2)\le\varepsilon$. By induction, $\eta_j,\zeta_j\le\varepsilon$ for all $j\ge j_0$, so the two displayed bounds hold for all $j\ge j_0$. Consequently, $(1-\mathbb E_{\mathrm{diag}})B_j^0\to0$ and $(\mathbb E_{\mathrm{diag}}B_j^0)$ is a Cauchy sequence, both at the geometric rate $q'$. Thus $B_j^0$ converges at this rate to a positive diagonal matrix, which must be the cluster point $I$. As all norms on $M_m$ are equivalent, we obtain the claim with $\rho:=q'$, which depends only on $m$ and $\alpha$, after enlarging $C$ to account for the initial segment.
\end{proof}

\begin{remark}\label{rem:gaps}
The rate $\rho$ furnished by the proof of Proposition~\ref{prop:old} tends to $1$ as $m\to\infty$, and thus the proof gives no estimate that is uniform in the dimension. Indeed, the multiplier in \eqref{eq:mult} decreases in $\abs z$, and satisfies
\[
 \frac{\cosh((2\alpha-1)z)}{\cosh z}=1-2\alpha(1-\alpha)z^2+O(z^4)\qquad(z\to0).
\]
The $L^2$-norm $q$ of $\mathcal M_{D_m}$ on the self-adjoint matrices with zero diagonal is the largest of the off-diagonal multipliers, so it is the multiplier at neighbouring eigenvalues of $D_m$, for which $z=1/m$. Hence $q=1-2\alpha(1-\alpha)m^{-2}+O(m^{-4})$, and as $\rho=q'>q$, we get $\rho\to1$.
\end{remark}

\section{Perturbing a given matrix to stay close to a slow Aluthge orbit}\label{sec:insert}

In this section, we prove Proposition~\ref{prop:step}, the main step in the construction of the operator $T$ of the Main Theorem. We fix $m \ge 1$ and a matrix $A=SD_mS^{-1}$ similar to $D_m$, with the columns of $S$ rescaled as in Proposition~\ref{prop:old}, so that the matrices $B_j^0$ of \eqref{eq:B0} satisfy $\norm{B_j^0-I}\le C\rho^j$. Let $d=mr$, where $r\to\infty$. Using the Kronecker product of \S~\ref{sec:prelim}, we have
\[
 D:=D_d=D_m\otimes D_r^{1/m},
\]
as the entry of the right-hand side in position $cr+u$ is $e^{(m-1-2c)/m}e^{(r-1-2u)/(rm)}=e^{(d-1-2(cr+u))/d}$. We write $P:=\mathcal P_d$ and $P_j:=\D^j(P)$. The constants in this section may depend on $A$, $m$ and $\alpha$, but not on $r$.

We take $A^{(d)}:=X_0PX_0^{-1}$ with $X_0:=(S\otimes I_r)(I+\Gamma)$, where the \emph{correction} $\Gamma$, of size $O(1/d)$, is chosen below. Then $A^{(d)}$ is within $O(1/d)$ of $(S\otimes I_r)D(S\otimes I_r)^{-1}=A\otimes D_r^{1/m}$. Let $X_j$ be the implementing similarities of the Aluthge orbits of $A^{(d)}$ and $P$, starting from $X_0$, and let $B_j=X_j^*X_j$. By Corollary~\ref{cor:track}, it suffices to make $\norm{B_l-I}_2=o(1/d)$ at a time $l$ of order $\log d$, which we fix below. With $O(1/d)$ in place of $o(1/d)$, the corollary would only bound the error by a constant.

To compute $B_l$ to first order, we compare $B_j$ with $\bar B_j:=B_j^0\otimes I_r$. This is the sequence $B_j$ for $\Gamma=0$ and with $P$ replaced by $D$ (Lemma~\ref{lem:tensorrec}), and it converges to $I$ geometrically. Expanding the recursion \eqref{eq:Brec} to first order about $(D,\bar B_j)$ gives the \emph{linearized recursion}
\begin{equation}\label{eq:linrec}
 H_{j+1}=L_jH_j+K_j(P_j-D)
\end{equation}
for an approximation $H_j$ of $B_j-\bar B_j$, where $L_j$ and $K_j$ are the partial derivatives of $\F$ at $(D,\bar B_j)$ in $B$ and in $P$ (see Lemma~\ref{lem:linmaps}). As $\partial_P\F(D,I)=0$, the map $K_j$ is of the order of $\bar B_j-I$. By Lemma~\ref{lem:accuracy},
\[
 B_l-I=(\bar B_l-I)+Y_l+J_l+o(1/d)
\]
in $L^2$-norm. Here $\bar B_l-I=O(1/d^2)$ by Lemma~\ref{lem:tensorrec}. The \emph{response} $Y_l$ to the deviation of $P_j$ from $D$ solves \eqref{eq:linrec} with $P_j-D$ replaced by its main part $W$ and with $Y_0=0$ (Lemmas~\ref{lem:short} and~\ref{lem:response}), and the response $J_l$ to the correction solves \eqref{eq:linrec} without the term $K_j(P_j-D)$ and satisfies $J_l=2\Gamma+o(1/d)$ (Lemma~\ref{lem:propagate}).

The bound $\norm{Y_l}=O(1/d)$ of Lemma~\ref{lem:response} is too weak for our purposes. The eigenvalues of $D$ fall into $m$ \emph{eigenvalue clusters} of $r$ consecutive eigenvalues, one between $e^{-1/m}\lambda$ and $e^{1/m}\lambda$ for each eigenvalue $\lambda$ of $A$. As explained in the introduction, the entries of $Y_l$ joining different clusters are $o(1/d)$ at time $l$. Indeed, once the $m-1$ entries of $W_d$ joining neighbouring eigenvalues in different clusters are discarded (Lemma~\ref{lem:short}), the linearized recursion multiplies these entries by at most a constant $\kappa<1$ at each step, up to errors that decay geometrically in $j$ (Lemma~\ref{lem:response}). The entries inside a cluster, on the other hand, barely decay before time $l$, and we cancel them by the choice $\Gamma=-\tfrac12\,\mathbb EY_l$, where $\mathbb E$ keeps the entries inside the clusters and replaces the others by $0$.

Once and for all, we fix
\[
 l=l_d:=\lceil C_0\log d\rceil,\qquad\text{where } C_0:=2/\log(1/\rho),
\]
so that $\rho^l\le 1/d^2$; this is one of the sequences $l_d=o(d^2)$ of Proposition~\ref{prop:spin}. Of this choice, we only use the properties $l\to\infty$ (here and in Proposition~\ref{prop:indstep}), $l=o(d)$ and $\rho^l=O(1/d^2)$. Combining Lemmas~\ref{lem:tensorrec}, \ref{lem:propagate} and~\ref{lem:accuracy} with the choice of $\Gamma$, we shall obtain
\[
 B_l-I=(1-\mathbb E)Y_l+O\big(l/d^2+d^{-3/2}\big)
\]
in $L^2$-norm. The error term collects $\bar B_l-I$, which is $O(1/d^2)$ by the choice of $l$ (Lemma~\ref{lem:tensorrec}), the terms of order $l/d^2$ that the drift of $P_j$ away from $P$, the Taylor remainders and the propagation of $\Gamma$ produce over $l$ steps (Lemmas~\ref{lem:short}, \ref{lem:propagate} and~\ref{lem:accuracy}), and a term of order $d^{-3/2}$ coming from the $m-1$ entries of $W_d$ deleted in Lemma~\ref{lem:short}. All of these are $o(1/d)$ as $l=o(d)$, while $(1-\mathbb E)Y_l=o(1/d)$ as $l\to\infty$ (Lemma~\ref{lem:response}). In the statements of this section, the objects fixed so far, namely $m$, $A=SD_mS^{-1}$, $r$, $d=mr$, $D$, $P$, $P_j$, $\bar B_j$ and $l$, are used without further mention.

\begin{lemma}\label{lem:tensorrec}
$\F(D,B\otimes I_r)=\F(D_m,B)\otimes I_r$ for every positive invertible $B\in M_m$. In particular, the matrices $\bar B_j=B_j^0\otimes I_r$ satisfy $\bar B_{j+1}=\F(D,\bar B_j)$, that is, $(\bar B_j)$ is the sequence $B_j$ of \eqref{eq:similarity} for the implementing similarities of the Aluthge orbit of $A\otimes D_r^{1/m}$ and the constant Aluthge orbit of $D$, starting from $X_0=S\otimes I_r$. Moreover, $\norm{\bar B_j-I}\le C\rho^j$ and $\norm{\bar B_l-I}=O(1/d^2)$.
\end{lemma}
\begin{proof}
Let $B'\in M_m$ be positive and invertible, and let $D'\in M_r$ be positive diagonal. Then $(B\otimes I)^{-1/2}(B'\otimes D')(B\otimes I)^{-1/2}=B^{-1/2}B'B^{-1/2}\otimes D'$, and hence
\[
 (B\otimes I)\#_\alpha(B'\otimes D')=(B\#_\alpha B')\otimes D'^{\alpha}.
\]
Now $D=D_m\otimes D_r^{1/m}$ gives $D(B\otimes I)D=D_mBD_m\otimes D_r^{2/m}$. Taking $B'=D_mBD_m$ and $D'=D_r^{2/m}$, and multiplying on both sides by $D^{-\alpha}=D_m^{-\alpha}\otimes D_r^{-\alpha/m}$, we obtain $\F(D,B\otimes I)=\F(D_m,B)\otimes I$. The remaining assertions follow from Proposition~\ref{prop:recursion}(b), the identity $\D(D)=D$, Proposition~\ref{prop:old} and the choice of $l$.
\end{proof}

\begin{lemma}\label{lem:short}
Let $W$ be the matrix $W_d$ of Lemma~\ref{lem:expand} with its $m-1$ entries in the positions $(cr-1,cr)$, $1\le c<m$, set to zero. Then $\norm{W}=O(1/d)$, $\norm{P_j}\le\norm{P}=O(1)$, and uniformly for $j\le l$,
\begin{equation}\label{short}
 \|P_j-D\|=O(1/d),\qquad
 \|P_j-D-W\|_2=O(d^{-3/2}+l/d^2) .
\end{equation}
\end{lemma}
\begin{proof}
The estimate $\norm{W}\le\norm{W_d}=O(1/d)$ is part of Lemma~\ref{lem:expand}, and $\norm{P_j}\le\norm{P}$ was noted in the proof of Corollary~\ref{cor:track}. The part of $W_d$ that was deleted has rank at most $m-1$ and entries of size $O(1/d)$. As the matrix trace is normalized and $m$ is fixed, the $L^2$-norm of this part is $O(1/d)\sqrt{(m-1)/d}=O(d^{-3/2})$. By Lemma~\ref{lem:angles}(a), $P_j=U_{\theta_j}\Sym^{d-1}(G(w_j))U_{\theta_j}^*$, where
$|w_j-w_0|=O(jd^{-4})$ and $|\theta_j|=O(j/d^2)$ by Lemma~\ref{lem:angles}(b) and its proof, and
$\|G(w_j)-I\|=O(1/d)$. We use two elementary estimates for $2\times2$ matrices. The first holds for every $Y$ and every rotation $Q_\theta$, and the second (which follows by telescoping) holds for all $Y,Y'$ of norm at most $1+O(1/d)$:
\begin{gather*}
 \|Q_\theta YQ_\theta^*-Y\|=\|Q_\theta(Y-I)Q_\theta^*-(Y-I)\|\le2|\theta|\,\|Y-I\|,\\
 \|Y^{\otimes(d-1)}-Y'^{\otimes(d-1)}\|\le(d-1)(1+O(1/d))^{d-2}\|Y-Y'\|=O(d)\|Y-Y'\| .
\end{gather*}
By the first estimate and the identity $\|G(w_j)-G(w_0)\|=|w_j-w_0|$, the matrix $Q_{\theta_j}G(w_j)Q_{\theta_j}^*$ differs from $G(w_0)$ by $O(jd^{-3})$. As $P_j=\Sym^{d-1}(Q_{\theta_j}G(w_j)Q_{\theta_j}^*)$ and $P=\Sym^{d-1}(G(w_0))$, the second estimate now gives $\norm{P_j-P}=O(j/d^2)=O(l/d^2)$ for $j\le l$. Together with $P=D+W_d+O(1/d^2)$ (Lemma~\ref{lem:expand}), $\norm{W_d}=O(1/d)$, $\norm{W_d-W}_2=O(d^{-3/2})$ and $l=o(d)$, this proves \eqref{short}.
\end{proof}

From now on, we write the row indices of $M_d$ as $(c,u)$ and the column indices as $(c',v)$, with $0\le c,c'<m$ and $0\le u,v<r$. The $c^{\mathrm{th}}$ block of indices then corresponds to the $c^{\mathrm{th}}$ eigenvalue cluster. Let $\mathbb E\colon M_d\to M_d$ denote the projection that keeps the entries with $c=c'$ and replaces the others by $0$. We also grade matrices by $v-u$: a matrix has degree $q$ if its entry at $(c,u),(c',v)$ vanishes unless $v-u=q$. The degree of a product is the sum of the degrees, and taking adjoints changes the sign of the degree. The matrices $D$, $\bar B_j$ and all functions of them have degree $0$, and $W$ has degree $1$, as the entries of $W_d$ joining different blocks were removed. Figure~\ref{fig:block} illustrates the index pattern.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.375]
\fill[gray!15] (0,0) rectangle (4,-4);
\fill[gray!15] (4,-4) rectangle (8,-8);
\fill[gray!15] (8,-8) rectangle (12,-12);
\draw[step=1,gray!60,very thin] (0,-12) grid (12,0);
\draw[thick] (0,0) rectangle (12,-12);
\draw[thick] (4,0)--(4,-12); \draw[thick] (0,-4)--(12,-4);
\draw[thick] (8,0)--(8,-12); \draw[thick] (0,-8)--(12,-8);
\fill (1,0) rectangle (2,-1);
\fill (2,-1) rectangle (3,-2);
\fill (3,-2) rectangle (4,-3);
\draw[thick] (4,-3)--(5,-4); \draw[thick] (4,-4)--(5,-3);
\fill (5,-4) rectangle (6,-5);
\fill (6,-5) rectangle (7,-6);
\fill (7,-6) rectangle (8,-7);
\draw[thick] (8,-7)--(9,-8); \draw[thick] (8,-8)--(9,-7);
\fill (9,-8) rectangle (10,-9);
\fill (10,-9) rectangle (11,-10);
\fill (11,-10) rectangle (12,-11);
\draw[thick] (0.20,-1.20) rectangle (0.80,-1.80);
\draw[thick] (1.20,-2.20) rectangle (1.80,-2.80);
\draw[thick] (2.20,-3.20) rectangle (2.80,-3.80);
\draw[thick] (4.20,-5.20) rectangle (4.80,-5.80);
\draw[thick] (5.20,-6.20) rectangle (5.80,-6.80);
\draw[thick] (6.20,-7.20) rectangle (6.80,-7.80);
\draw[thick] (8.20,-9.20) rectangle (8.80,-9.80);
\draw[thick] (9.20,-10.20) rectangle (9.80,-10.80);
\draw[thick] (10.20,-11.20) rectangle (10.80,-11.80);
\fill (5.5,-0.5) circle (0.22);
\fill (4.5,-1.5) circle (0.22);
\fill (6.5,-1.5) circle (0.22);
\fill (5.5,-2.5) circle (0.22);
\fill (7.5,-2.5) circle (0.22);
\fill (6.5,-3.5) circle (0.22);
\fill (9.5,-0.5) circle (0.22);
\fill (8.5,-1.5) circle (0.22);
\fill (10.5,-1.5) circle (0.22);
\fill (9.5,-2.5) circle (0.22);
\fill (11.5,-2.5) circle (0.22);
\fill (10.5,-3.5) circle (0.22);
\fill (1.5,-4.5) circle (0.22);
\fill (0.5,-5.5) circle (0.22);
\fill (2.5,-5.5) circle (0.22);
\fill (1.5,-6.5) circle (0.22);
\fill (3.5,-6.5) circle (0.22);
\fill (2.5,-7.5) circle (0.22);
\fill (9.5,-4.5) circle (0.22);
\fill (8.5,-5.5) circle (0.22);
\fill (10.5,-5.5) circle (0.22);
\fill (9.5,-6.5) circle (0.22);
\fill (11.5,-6.5) circle (0.22);
\fill (10.5,-7.5) circle (0.22);
\fill (1.5,-8.5) circle (0.22);
\fill (0.5,-9.5) circle (0.22);
\fill (2.5,-9.5) circle (0.22);
\fill (1.5,-10.5) circle (0.22);
\fill (3.5,-10.5) circle (0.22);
\fill (2.5,-11.5) circle (0.22);
\fill (5.5,-8.5) circle (0.22);
\fill (4.5,-9.5) circle (0.22);
\fill (6.5,-9.5) circle (0.22);
\fill (5.5,-10.5) circle (0.22);
\fill (7.5,-10.5) circle (0.22);
\fill (6.5,-11.5) circle (0.22);
\node[above] at (2,0.1) {\small $c'=0$}; \node[above] at (6,0.1) {\small $c'=1$}; \node[above] at (10,0.1) {\small $c'=2$};
\node[left] at (-0.2,-2) {\small $c=0$}; \node[left] at (-0.2,-6) {\small $c=1$}; \node[left] at (-0.2,-10) {\small $c=2$};
\end{tikzpicture}
\caption{Indices $(c,u)$ for $m=3$, $r=4$. Shaded: the diagonal blocks retained by $\mathbb E$. Black: the entries of $W$, the first superdiagonal with the two block-crossing entries (crossed) removed. Open squares: the mirror images of the black entries. The matrix $\mathbb EY_l$ is supported on the black and open squares, and is cancelled in $B_l-I$ by the choice $\Gamma=-\tfrac12\mathbb EY_l$. Dots: the positions with $c\ne c'$ and $|u-v|=1$, where $(1-\mathbb E)Y_l$ is supported.}
\label{fig:block}
\end{figure}

\begin{lemma}\label{lem:linmaps}
Let $L_j:=\partial_B\F(D,\bar B_j)\colon M_d^{\mathrm{sa}}\to M_d^{\mathrm{sa}}$ and $K_j:=\partial_P\F(D,\bar B_j)\colon M_d\to M_d^{\mathrm{sa}}$, and let $\mathcal M_D$ be the Schur multiplier of Lemma~\ref{lem:mult}. Let $\mathbb E$ and the degree of a matrix be as defined before Figure~\ref{fig:block}. Then we have the following:
\begin{enumerate}
\item[\textup{(a)}] For the norms induced by the $L^2$-norm and the operator norm,
\begin{equation}\label{prod}
 \|L_j-\mathcal M_D\|_{p\to p}+\|K_j\|_{p\to p}\le C\rho^j ,\qquad p=2,\infty .
\end{equation}
\item[\textup{(b)}] Every product $L_jL_{j-1}\cdots L_i$ is bounded by $\prod_{k\ge0}(1+C\rho^k)$ in $L^2$-norm and in operator norm.
\item[\textup{(c)}] If $H\in M_d^{\mathrm{sa}}$ lies in the span of the matrices of degrees $\pm1$, then so does $L_jH$. Moreover, $K_jW$ lies in that span.
\item[\textup{(d)}] $\mathcal M_D$ commutes with $\mathbb E$, and on the entries with $c\ne c'$ and $|u-v|=1$ the multiplier \eqref{eq:mult} is at most $\kappa<1$, where $\kappa$ depends only on $m$ and $\alpha$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) When the base point moves from $(D,I)$ to $(D,\bar B_j)$, each partial derivative of $\F$ changes by $O(\rho^j)$ in both induced norms, by the second-derivative bounds of Lemma~\ref{lem:deriv} and the estimate $\|\bar B_j-I\|=O(\rho^j)$ of Lemma~\ref{lem:tensorrec}. As $\partial_P\F(D,I)=0$ (Lemma~\ref{lem:mult}(d)), the assertion follows.

(b) By (a) and Lemma~\ref{lem:mult}(b),(c), $\norm{L_j}\le1+C\rho^j$ with respect to both the $L^2$-norm and the operator norm on $M_d^{\mathrm{sa}}$. As $\prod_k(1+C\rho^k)<\infty$, the claim follows.

(c) Using the resolvent formulas in the proof of Lemma~\ref{lem:deriv}, we may write the derivative of $\F$ at $(D,\bar B_j)$ in a direction $H$ as an integral of products in which $H$ or $H^*$ appears exactly once, the other factors being resolvents and powers of $D$, $\bar B_j$ and of products of these, all of degree $0$. If $H$ has degree $q$, such a product has degree $\pm q$. Thus the derivative maps the span of the matrices of degrees $\pm1$ into itself, and the assertion follows, as $W$ has degree $1$.

(d) Clearly $\mathbb E$, being a Schur multiplier itself, commutes with $\mathcal M_D$. If $c\ne c'$ and $|u-v|=1$, then the logarithms of the corresponding diagonal entries of $D$ differ by at least $2(r-1)/d\ge1/m$ (for $r\ge2$) and by less than $2$. Thus $|z|\in[1/(2m),1)$ in \eqref{eq:mult}, and the claim holds with
\[
 \kappa:=\max_{1/(2m)\le|z|\le1}\frac{\cosh((2\alpha-1)z)}{\cosh z}<1 . \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:response}
Let $L_j$, $K_j$ and $\mathbb E$ be as in Lemma~\ref{lem:linmaps}, and $W$ as in Lemma~\ref{lem:short}. Define
\[
 Y_0:=0,\qquad Y_{j+1}:=L_jY_j+K_jW .
\]
Then each $Y_j$ is self-adjoint and lies in the span of degrees $\pm1$, $\sup_j\norm{Y_j}\le C/d$, and
\begin{equation}\label{far}
 \|(1-\mathbb E)Y_l\|_2=o(1/d),\qquad \|[D,\mathbb EY_l]\|=O(1/d^2) .
\end{equation}
\end{lemma}
\begin{proof}
The $Y_j$ are self-adjoint, as $L_j$ and $K_j$ take values in $M_d^{\mathrm{sa}}$, and the statement about degrees follows from Lemma~\ref{lem:linmaps}(c) by induction. Unrolling the recursion, and using Lemma~\ref{lem:linmaps}(a),(b) and Lemma~\ref{lem:short}, we find that
\[
 Y_j=\sum_{i<j}L_{j-1}\cdots L_{i+1}K_iW,\qquad
 \norm{Y_j}\le\prod_{k\ge0}(1+C\rho^k)\sum_{i\ge0}C\rho^i\norm{W}=O(1/d).
\]
For the first estimate in \eqref{far}, note that every nonzero entry of $(1-\mathbb E)Y_j$ has $c\ne c'$ and $|u-v|=1$, and that $1-\mathbb E$ is an $L^2$-contraction commuting with $\mathcal M_D$. Applying $1-\mathbb E$ to $Y_{j+1}=\mathcal M_DY_j+(L_j-\mathcal M_D)Y_j+K_jW$, and using Lemma~\ref{lem:linmaps}(d) and \eqref{prod}, we get
\[
 \|(1-\mathbb E)Y_{j+1}\|_2
 \le\|\mathcal M_D(1-\mathbb E)Y_j\|_2+\|(L_j-\mathcal M_D)Y_j\|_2+\|K_jW\|_2
 \le\kappa\|(1-\mathbb E)Y_j\|_2+C\rho^j/d ,
\]
whence $\|(1-\mathbb E)Y_l\|_2\le l\max(\kappa,\rho)^{l-1}C/d$, which is $o(1/d)$ as $l\to\infty$. As for the second estimate, the nonzero entries of $[D,\mathbb EY_l]$ lie in positions $(c,u),(c,v)$ with $|u-v|=1$, and each of them is the product of an entry of $\mathbb EY_l$ (of size $O(1/d)$) and the difference of two adjacent diagonal entries of $D$ (also of size $O(1/d)$). As each row and each column of $[D,\mathbb EY_l]$ has at most two nonzero entries, its operator norm is $O(1/d^2)$.
\end{proof}

\begin{lemma}\label{lem:propagate}
Let $L_j$ be as in Lemma~\ref{lem:linmaps}. Let $\Gamma$ be a self-adjoint matrix with $\norm{\Gamma}=O(1/d)$ and $\norm{[D,\Gamma]}=O(1/d^2)$, and define
\[
 J_0:=\Gamma\bar B_0+\bar B_0\Gamma,\qquad J_{j+1}:=L_jJ_j .
\]
Then each $J_j$ is self-adjoint, and
\begin{equation}\label{equiv}
 \norm{J_j-(\Gamma\bar B_j+\bar B_j\Gamma)}=O(j/d^2)\quad\text{uniformly in }j,
 \qquad\text{whence}\qquad
 J_l=2\Gamma+O(l/d^2).
\end{equation}
\end{lemma}
\begin{proof}
Observe that $J_0$ is the first-order change of $\bar B_0$ when $S\otimes I_r$ is replaced by $(S\otimes I_r)(I+\Gamma)$, as $(I+\Gamma)\bar B_0(I+\Gamma)-\bar B_0=J_0+O(\norm{\Gamma}^2)$. Since $L_j$ takes values in $M_d^{\mathrm{sa}}$, each $J_j$ is self-adjoint. Let $\tilde J_j:=\Gamma\bar B_j+\bar B_j\Gamma$, so that $\tilde J_0=J_0$. (If $\Gamma$ commuted with $D$, congruence covariance would give $J_j=\tilde J_j$ for all $j$.) Our first step is the estimate $\norm{L_j\tilde J_j-\tilde J_{j+1}}=O(1/d^2)$, uniformly in $j$. Write $B=\bar B_j$ and $\Gamma_t:=I+t\Gamma$. By congruence covariance,
\[
 (\Gamma_tB\Gamma_t)\#_\alpha(\Gamma_tDBD\Gamma_t)=\Gamma_t(B\#_\alpha DBD)\Gamma_t ,
\]
whereas in $\F(D,\Gamma_tB\Gamma_t)$, the second argument of the mean is $D\Gamma_tB\Gamma_tD$. Thus the first arguments agree, while the $t$-derivatives at $0$ of the second arguments differ by $[D,\Gamma]BD-DB[D,\Gamma]$. Arguing as in Lemma~\ref{lem:deriv}, one sees that the derivative of $(B_1,B_2)\mapsto B_1\#_\alpha B_2$ is bounded on sets of uniformly bounded positive matrices with uniformly bounded inverses. Hence the derivative at $0$ of $\F(D,\Gamma_tB\Gamma_t)$, which is $L_j\tilde J_j$, lies within $O(\|[D,\Gamma]\|)$ of
\[
 D^{-\alpha}\big(\Gamma(B\#_\alpha DBD)+(B\#_\alpha DBD)\Gamma\big)D^{-\alpha}.
\]
Moving $\Gamma$ past $D^{-\alpha}$, at a cost of $O(\|[D^{-\alpha},\Gamma]\|)$, and using $D^{-\alpha}(B\#_\alpha DBD)D^{-\alpha}=\F(D,B)=\bar B_{j+1}$, we can turn this expression into $\Gamma\bar B_{j+1}+\bar B_{j+1}\Gamma=\tilde J_{j+1}$. Finally, $\|[D^{-\alpha},\Gamma]\|\le C\|[D,\Gamma]\|$, as follows from the formulas
\[
 x^{-\alpha}=\frac{\sin\pi\alpha}{\pi}\int_0^\infty t^{-\alpha}(x+t)^{-1}\,dt,\qquad [(D+t)^{-1},\Gamma]=(D+t)^{-1}[\Gamma,D](D+t)^{-1}.
\]
Since $\norm{[D,\Gamma]}=O(1/d^2)$ by hypothesis, this proves the claim.

Now $J_0=\tilde J_0$ and
\[
 J_{j+1}-\tilde J_{j+1}=L_j(J_j-\tilde J_j)+(L_j\tilde J_j-\tilde J_{j+1}),
\]
so the first estimate in \eqref{equiv} follows from the bound on products of the $L_j$ in operator norm (Lemma~\ref{lem:linmaps}(b)). The second estimate follows from the first, since $\tilde J_l=2\Gamma+O(d^{-3})$ by $\bar B_l=I+O(1/d^2)$ (Lemma~\ref{lem:tensorrec}).
\end{proof}

\begin{lemma}\label{lem:accuracy}
Let $\Gamma$ be a matrix satisfying the hypotheses of Lemma~\ref{lem:propagate}, and put
\[
 X_0:=(S\otimes I_r)(I+\Gamma),\qquad A^{(d)}:=X_0PX_0^{-1},
\]
and let $X_j$ be the implementing similarities \eqref{eq:similarity} of the Aluthge orbits of $A^{(d)}$ and $P$, starting from $X_0$, with $B_j=X_j^*X_j$. Then $A^{(d)}$ is similar to $D_d$, $\norm{A^{(d)}-A\otimes D_r^{1/m}}=O(1/d)$, the matrices $X_0$ and $X_0^{-1}$ are bounded uniformly in $d$, and, with $Y_l$ and $J_l$ as in Lemmas~\ref{lem:response} and~\ref{lem:propagate},
\[
 \norm{B_l-\bar B_l-Y_l-J_l}_2=o(1/d) .
\]
\end{lemma}
\begin{proof}
Clearly $A^{(d)}$ is similar to $P$, and hence to $D_d$ by Lemma~\ref{lem:expand}. As $\|\Gamma\|=O(1/d)$ and $P=D+O(1/d)$, we have $A^{(d)}=(S\otimes I_r)(D+O(1/d))(S\otimes I_r)^{-1}=A\otimes D_r^{1/m}+O(1/d)$, and the uniform bounds on $X_0$ and $X_0^{-1}$ are evident. Let $\Xi_j:=B_j-\bar B_j$. We first show that $\Xi_j=O(1/d)$ for $j\le l$, and then compare $\Xi_l$ with $Y_l+J_l$. From $B_0=X_0^*X_0=(I+\Gamma)\bar B_0(I+\Gamma)$, we get $\Xi_0=J_0+\Gamma\bar B_0\Gamma=J_0+O(1/d^2)$. Recall that $B_{j+1}=\F(P_j,B_j)$ and $\bar B_{j+1}=\F(D,\bar B_j)$. Taylor's formula in both variables at $(D,\bar B_j)$, together with Lemma~\ref{lem:deriv}, gives
\[
 \Xi_{j+1}=L_j\Xi_j+K_j(P_j-D)+R_j,\qquad
 \|R_j\|\le C_1(\|\Xi_j\|+\|P_j-D\|)^2 ,
\]
as long as $(P_j,B_j)$ remains in a fixed set $\mathcal N_\omega$ (cf.\ the remark following Lemma~\ref{lem:deriv}); note that $\Xi_j$, $K_j(P_j-D)$ and $R_j$ are self-adjoint. Unrolling the recursion, we get
\[
 \Xi_j=L_{j-1}\cdots L_0\Xi_0+\sum_{i<j}L_{j-1}\cdots L_{i+1}\big(K_i(P_i-D)+R_i\big).
\]
By Lemma~\ref{lem:linmaps}(b), \eqref{short} and \eqref{prod}, the terms coming from $\Xi_0$ and from the $K_i(P_i-D)$ contribute at most $C_2/d$ to $\|\Xi_j\|$ for every $j\le l$. If $\|\Xi_i\|\le2C_2/d$ for all $i<j$, then the remainders contribute at most $C_3l/d^2$, which is less than $C_2/d$ for large $d$. By induction, $\max_{j\le l}\|\Xi_j\|\le2C_2/d$; in particular, all the points $(P_j,B_j)$, $j\le l$, stay inside a fixed set $\mathcal N_\omega$. It follows that $\norm{R_j}_2\le\norm{R_j}=O(1/d^2)$ uniformly for $j\le l$. Now $\Psi_j:=\Xi_j-Y_j-J_j$ satisfies $\Psi_0=\Gamma\bar B_0\Gamma=O(1/d^2)$, and subtracting the recursions for $Y_j$ and $J_j$ from that for $\Xi_j$, we find that
\[
 \Psi_{j+1}=L_j\Psi_j+K_j(P_j-D-W)+R_j.
\]
Hence, by the $L^2$-norm product bound of Lemma~\ref{lem:linmaps}(b), \eqref{prod} and \eqref{short},
\[
 \|\Psi_l\|_2
 \le C_4\Big((1+l)/d^2
   +\sum_{j<l}\rho^j\|P_j-D-W\|_2\Big)=O(l/d^2+d^{-3/2})=o(1/d). \qedhere
\]
\end{proof}

\begin{proposition}\label{prop:step}
Let $A=SD_mS^{-1}$ be a matrix similar to $D_m$, with the columns of
$S$ rescaled as in Proposition~\ref{prop:old}, and let $d=mr$ with $r\to\infty$.
There are matrices $A^{(d)}\in M_d$ similar to $D_d$ and integers
$l=l_d\to\infty$ with $l=O(\log d)$ such that
\[
 \|A^{(d)}-A\otimes D_r^{1/m}\|\longrightarrow0,\qquad
 \|\D^{d^2}(A^{(d)})-\D^l(A^{(d)})\|_2\longrightarrow b
 \qquad (d\to\infty),
\]
where $b = 2c_\alpha$ is as in Proposition~\ref{prop:spin}.
\end{proposition}
\begin{proof}
We take $l=l_d$ as fixed before Lemma~\ref{lem:tensorrec}, and set
\[
 \Gamma:=-\tfrac12\,\mathbb EY_l .
\]
Note that $Y_l$ is defined in terms of $D$, the $\bar B_j$ and $W$ alone, and so does not depend on $\Gamma$. For every $Y\in M_d$, we have $\mathbb EY=\sum_cp_cYp_c$, where $p_c$ is the projection onto the coordinates $(c,u)$, $0\le u<r$, of the $c^{\mathrm{th}}$ block. Thus $\mathbb E$ maps self-adjoint matrices to self-adjoint matrices, and $\norm{\mathbb EY}=\max_c\norm{p_cYp_c}\le\norm{Y}$. Combined with Lemma~\ref{lem:response}, this shows that $\Gamma$ is self-adjoint with $\norm{\Gamma}=O(1/d)$, and that $\norm{[D,\Gamma]}=O(1/d^2)$. Let $A^{(d)}$ and $B_j$ be as in Lemma~\ref{lem:accuracy}. By Lemmas~\ref{lem:accuracy}, \ref{lem:propagate} and \ref{lem:tensorrec},
\[
 B_l-I=(\bar B_l-I)+Y_l+J_l+o(1/d)=Y_l+2\Gamma+o(1/d)=(1-\mathbb E)Y_l+o(1/d),
\]
and therefore $\norm{B_l-I}_2=o(1/d)$ by \eqref{far}. As $X_0$ and $X_0^{-1}$ are bounded uniformly in $d$, there is $\mu>0$, independent of $d$, with $B_0\ge\mu I$, and $\norm{P}=O(1)$ by Lemma~\ref{lem:short}. Let $X_l=VB_l^{1/2}$ be the polar decomposition of $X_l$, with $V$ unitary. Applying Corollary~\ref{cor:track} with $k=l$ and with $k=d^2$, we get
\[
 \|\D^j(A^{(d)})-VP_jV^*\|_2=O(d)\,\norm{B_l-I}_2=o(1)\qquad\text{for } j=l \text{ and } j=d^2,
\]
with the same $V$ at both times. As the $L^2$-norm is unitarily invariant, it follows that
\[
 \|\D^{d^2}(A^{(d)})-\D^l(A^{(d)})\|_2=\|P_{d^2}-P_l\|_2+o(1),
\]
and the right-hand side tends to $b$ by Proposition~\ref{prop:spin}, as $l=o(d^2)$.
\end{proof}

\begin{remark}\label{rem:shape}
Two natural shortcuts suggest themselves, and we explain here why neither serves the present argument. As $\D(A\otimes\Omega)=\D(A)\otimes\D(\Omega)$, it is tempting to take $A^{(d)}=A\otimes\Omega$ in Proposition~\ref{prop:step}, with $\Omega\in M_r$ similar and close to $D_r^{1/m}$, and with late iterates far apart in its own Aluthge orbit. This approach is destined to fail, however. By H\"older's inequality, the $L^2$-norms $\norm{\Omega_j}_2$ of the iterates do not increase, and $\tr\Omega_j=\tr D_r^{1/m}\ge1$. Consequently,
\[
 \norm{\Omega_j-I}_2^2\le\norm{\Omega}^2-2\tr D_r^{1/m}+1\le e^{2/m}-1+o(1).
\]
As the Aluthge orbit of $A$ converges, the late tails of the Aluthge orbit of $A\otimes\Omega$ thus have $L^2$-diameter $O(m^{-1/2})$, which is not bounded below as $m=2^s$ grows in \S~\ref{sec:limit}. For this reason, we build $A^{(d)}$ from $\mathcal P_d$ instead. The matrix $\mathcal P_d$ is not constructed in the form $A\otimes\Omega$, and its superdiagonal entries couple the eigenvalue clusters of $A\otimes D_r^{1/m}$. The limiting $L^2$-distance $b$ between its iterates at times $l_d$ and $d^2$ reflects the spread of all the eigenvalues of $D_d$ over $[e^{-1},e]$ (cf.\ Lemma~\ref{lem:trace}), rather than the width of a single cluster.

The second shortcut would be to restrict the matrices $A$ so that no correction $\Gamma$ is needed. If $A$ is a unitary conjugate of $D_m$, we may take $S$ unitary. Then $X_0=S\otimes I_r$ is unitary, so that $B_j=I$ for all $j$ by Lemma~\ref{lem:Fprops}(a), and $\Gamma=0$ will do. However, the resulting matrix $A^{(d)}$ is similar, but not unitarily similar, to $D_d$, and the density argument of \S~\ref{sec:limit} has to deal with all local conjugates of $D_\infty$, including $\iota_{s+t}(A^{(d)})$. We also cannot replace $A$ by the normal limit $L$ of its Aluthge orbit, which is a unitary conjugate of $D_m$. The sets $\mathcal U_{\alpha',N}$ of \S~\ref{sec:limit} are defined by conditions on the operator itself, at time $0$, so the density argument needs $\iota_{s+t}(A^{(d)})$ to be close in operator norm to $\iota_s(A)$, which is in general far from $\iota_s(L)$.
\end{remark}

\section{Proof of the Main Theorem}\label{sec:limit}

In this section, we complete the proof of the Main Theorem. The finite-dimensional results of \S~\ref{sec:rot}--\S~\ref{sec:insert} enter only through the next proposition, which combines Proposition~\ref{prop:step} with Lemma~\ref{lem:embed}. Beyond this, the only ingredient we need is the Baire category theorem.

\begin{proposition}\label{prop:indstep}
Let $0<\alpha<1$, let $c_\alpha$ be the constant of Proposition~\ref{prop:spin}, let $A\in M_{2^s}$ be similar to $D_{2^s}$, and let
$N\in\N$ and $\eta>0$. Let $\iota_s$ be the map \eqref{eq:stage}. Then, for some $t\ge1$, there is a matrix $A'\in M_{2^{s+t}}$ similar to $D_{2^{s+t}}$ such that $\|\iota_{s+t}(A')-\iota_s(A)\|<\eta$ and the tail of the Aluthge orbit of
$\iota_{s+t}(A')$ after time $N$ has $L^2$-diameter greater than $c_\alpha$, that is,
\[
 \|\Delta_\alpha^{k}(\iota_{s+t}(A'))-\Delta_\alpha^{n}(\iota_{s+t}(A'))\|_2
 >c_\alpha \qquad\text{for some } k>n\ge N .
\]
\end{proposition}
\begin{proof}
Let $m=2^s$, and write $A=SD_mS^{-1}$, where the columns of $S$ are normalized as in Proposition~\ref{prop:old} for the parameter $\alpha$ (this does not change $A$). For $r=2^t$ and $d=mr$, let $A^{(d)}$ and $l_d$ be as in Proposition~\ref{prop:step}, for the parameter $\alpha$. Then $A^{(d)}\in M_{2^{s+t}}$ is similar to $D_{2^{s+t}}$, and in particular, invertible. By Lemma~\ref{lem:embed}(a), we have $\iota_s(A)=\iota_{s+t}(A\otimes D_r^{1/m})$. Since $\iota_{s+t}$ is linear, and $\norm{\iota_{s+t}(B)}\le e^{2^{-s-t}}\norm{B}\le e\norm{B}$ by Lemma~\ref{lem:embed}(c), it follows that
\[
 \|\iota_{s+t}(A^{(d)})-\iota_s(A)\|
 =\|\iota_{s+t}(A^{(d)}-A\otimes D_r^{1/m})\|
 \le e\,\|A^{(d)}-A\otimes D_r^{1/m}\|\longrightarrow0
 \quad(t\to\infty).
\]
By Lemma~\ref{lem:embed}(b), the Aluthge orbit of $\iota_{s+t}(A^{(d)})$ is the image under $\iota_{s+t}$ of the Aluthge orbit of $A^{(d)}$. Thus, using Lemma~\ref{lem:embed}(c) and the linearity of $\iota_{s+t}$, we have
\[
 \|\Delta_\alpha^{d^2}(\iota_{s+t}(A^{(d)}))-\Delta_\alpha^{l_d}(\iota_{s+t}(A^{(d)}))\|_2
 =\|D^{(s+t)}_{\mathrm{tail}}\|_2\,
 \|\Delta_\alpha^{d^2}(A^{(d)})-\Delta_\alpha^{l_d}(A^{(d)})\|_2 ,
\]
and the right-hand side tends to $b=2c_\alpha$ as $t\to\infty$, by Proposition~\ref{prop:step} and $\|D^{(s+t)}_{\mathrm{tail}}\|_2\to1$. Since $l_d\to\infty$ and $l_d=O(\log d)$, we choose $t$ so large that $N\le l_d<d^2$, $\norm{\iota_{s+t}(A^{(d)})-\iota_s(A)}<\eta$, and the $L^2$-distance between the iterates of $\iota_{s+t}(A^{(d)})$ at times $l_d$ and $d^2$ exceeds $c_\alpha$. It remains to put $A'=A^{(d)}$, $n=l_d$ and $k=d^2$.
\end{proof}

\begin{theorem}\label{thm:main}
Let $0 < \alpha < 1$, and let $c_\alpha$ be the constant of Proposition~\ref{prop:spin}. For every $\varepsilon > 0$, there is an invertible operator $T \in \Ac$ such that
\begin{enumerate}
    \item[\textup{(i)}] $\norm{T - D_\infty} < \varepsilon$;
    \item[\textup{(ii)}] for every $N \in \N$, the tail of the Aluthge orbit of $T$ after time $N$ has $L^2$-diameter greater than $c_\alpha$.
\end{enumerate}
Moreover, for every countable set $\Lambda \subseteq (0,1)$ and every $\varepsilon>0$, there is a $T$ satisfying \textup{(i)}, and satisfying \textup{(ii)} for every $\alpha \in \Lambda$.
\end{theorem}

\begin{proof}
Let $\Lambda\subseteq(0,1)$ be countable (the case of a single parameter corresponds to $\Lambda=\{\alpha\}$). Put $\delta:=\min(\varepsilon,e^{-1})/2$, and let $\mathcal S$ denote the set of local conjugates $\iota_s(A)$ of $D_\infty$ such that $\norm{\iota_s(A)-D_\infty}<\delta$. Note that $\mathcal S$ contains $\iota_0((1))=D_\infty$. Let $\mathcal X$ denote the norm closure of $\mathcal S$ in $\Rc$; being a closed subset of the Banach space $\Rc$, it is a complete metric space. Since every element of $\mathcal S$ lies in $\Ac$, which is norm closed, we have $\mathcal X\subseteq\Ac$. Moreover, every element of $\mathcal X$ lies within $\delta$ of $D_\infty$, and since $D_\infty\ge e^{-1}I$ and $\delta<e^{-1}$, every element of $\mathcal X$ is invertible, that is, $\mathcal X$ is contained in the set $\Rc^\times$ of invertible elements of $\Rc$, which we equip with the operator norm.

For $\alpha'\in\Lambda$ and $N\in\N$, let $\mathcal U_{\alpha',N}$ denote the set of operators $T \in \Rc^\times$ whose Aluthge orbit with respect to $\Delta_{\alpha'}$ has a tail after time $N$ of $L^2$-diameter greater than $c_{\alpha'}$, that is,
\[
 \mathcal U_{\alpha',N}
 :=\big\{T\in\Rc^\times:\ \norm{\Delta_{\alpha'}^k(T)-\Delta_{\alpha'}^n(T)}_2>c_{\alpha'}
   \text{ for some }k>n\ge N\big\}.
\]
By the remark after Definition~\ref{def:excursion}, applied to $\Delta_{\alpha'}$, each $\mathcal U_{\alpha',N}$ is open in $\Rc^\times$, so $\mathcal U_{\alpha',N}\cap\mathcal X$ is open in $\mathcal X$. There are only countably many such sets.

To see that $\mathcal U_{\alpha',N}\cap\mathcal X$ is dense in $\mathcal X$, let $T'\in\mathcal X$ and $\eta>0$. Pick $T''=\iota_s(A)\in\mathcal S$ with $\norm{T'-T''}<\eta/2$, and let $\eta':=\min(\eta/2,\,\delta-\norm{T''-D_\infty})>0$. Proposition~\ref{prop:indstep}, with $\alpha'$ in place of $\alpha$, provides $A'\in M_{2^{s+t}}$ similar to $D_{2^{s+t}}$ such that $\iota_{s+t}(A')\in\mathcal U_{\alpha',N}$ and $\norm{\iota_{s+t}(A')-T''}<\eta'$. Then $\norm{\iota_{s+t}(A')-D_\infty}<\eta'+\norm{T''-D_\infty}\le\delta$, i.e., $\iota_{s+t}(A')\in\mathcal S\subseteq\mathcal X$, and $\norm{\iota_{s+t}(A')-T'}<\eta'+\eta/2\le\eta$, as required.

The Baire category theorem, applied in the complete metric space $\mathcal X$, now tells us that the intersection of the countably many open dense sets $\mathcal U_{\alpha',N}\cap\mathcal X$ ($\alpha'\in\Lambda$, $N\in\N$) is dense in $\mathcal X$, and in particular nonempty. Any $T$ in this intersection is an invertible element of $\Ac$ with $\norm{T-D_\infty}\le\delta<\varepsilon$, so (i) holds. Moreover, $T$ lies in $\mathcal U_{\alpha',N}$ for all $\alpha'\in\Lambda$ and $N\in\N$, so (ii) holds for every $\alpha'\in\Lambda$.
\end{proof}

\begin{remark}\label{rem:generic}
Let $\mathcal X$ be as in the proof of Theorem~\ref{thm:main}. The intersection of the sets $\mathcal U_{\alpha',N}\cap\mathcal X$ is a dense $G_\delta$ subset of $\mathcal X$. It consists of the operators $T\in\mathcal X$ such that, for every $\alpha'\in\Lambda$, every tail of the Aluthge orbit of $T$ with respect to $\Delta_{\alpha'}$ has $L^2$-diameter greater than $c_{\alpha'}$. In particular, for all $T$ in a residual subset of $\mathcal X$, none of the Aluthge orbits of $T$ with respect to $\Delta_{\alpha'}$, $\alpha'\in\Lambda$, is Cauchy in $L^2$-norm. Thus, in the sense of Baire category, nonconvergence is the generic behaviour in $\mathcal X$, even though the local conjugates of $D_\infty$, which are dense in $\mathcal X$, have convergent Aluthge orbits.

This statement concerns the closed set $\mathcal X$ alone, and says nothing about the operators near $D_\infty$ outside $\mathcal X$, or about genericity in the sense of any measure. The set $\mathcal X$ is not even a neighbourhood of $D_\infty$ in $\Ac$. Indeed, every local conjugate of $D_\infty$ has spectrum $[e^{-1},e]$, being similar to $D_\infty$ (see \eqref{eq:spec}). If $T\in\mathcal X$ and $\lambda\in[e^{-1},e]$, then $T-\lambda I$ is a norm limit of operators that are not invertible, and so is not invertible itself, as the invertible operators form an open set. Thus the spectrum of every element of $\mathcal X$ contains $[e^{-1},e]$, whereas the spectrum of $D_\infty+i\varepsilon' I$ is $[e^{-1},e]+i\varepsilon'$, for every $\varepsilon'>0$.
\end{remark}

\section*{Acknowledgements}

The second-named author expresses sincere gratitude to Prof.\ Tirthankar Bhattacharyya for his support through the J.C. Bose Fellowship JCB/2021/000041 of ANRF, and the DST FIST program 2021 (TPN-700661) at the Indian Institute of Science. ChatGPT (OpenAI) and Claude (Anthropic) were used in developing, checking, and editing the manuscript. Responsibility for the mathematical claims and citations rests with the authors.

\end{document}